\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,hmargin=1.05in,vmargin=0.78in]{geometry}
\usepackage[unicode,colorlinks=true,linkcolor=black,citecolor=black,urlcolor=black]{hyperref}
\hypersetup{pdftitle={Maximizing level counts for Coulomb Riesz means near exponent one},pdfauthor={Yan Ru Pei},pdfkeywords={Coulomb Hamiltonian, Riesz means, Lieb-Thirring inequalities, semiclassical asymptotics, Hurwitz zeta function}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\ee}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Beta}{\mathrm B}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\,#1}}
\title{Maximizing level counts for Coulomb Riesz means\\near exponent one}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 10, 2026\quad (version 5)}
\begin{document}
\maketitle
\begin{center}\small\href{https://doi.org/10.5281/zenodo.25042295}{doi:10.5281/zenodo.25042295}\end{center}
\begin{center}\small \href{https://doi.org/10.5281/zenodo.25025545}{Version history: 10.5281/zenodo.25025545}\end{center}
\begin{abstract}
For the shifted Coulomb Hamiltonian in dimension \(d\ge4\), we determine how many distinct negative energy levels contribute when the ratio of its Riesz mean to the semiclassical integral is largest. A finite count attains the maximum for every \(0<\gamma<1\). As \(\gamma\uparrow1\), every sufficiently large integer \(N\) is the unique maximizing count on an open interval of exponents. At its upper endpoint \(\gamma_N\), exactly \(N\) and \(N+1\) tie. Put \(\ee=1-\gamma\). In dimension four, \(\ee\log N-\log(1/\ee)\to\log(3/2)\), and consecutive transitions are separated by an interval asymptotic to \(\log\log N/[N(\log N)^2]\). In each fixed dimension \(d\ge5\), \(\ee\log N\to L=\log((d-3)(d-1)/(d-4))\), and the spacing is asymptotic to \(L/[N(\log N)^2]\). We give the multiplicative prefactors for the count, the excess of the sharp ratio over one, and a more precise spacing formula in dimension four, where the second monomial in the multiplicity polynomial produces a pole at \(\gamma=1\).
In dimensions four and five we prove the full staircase on \(0<\gamma<1\). Every positive count wins on an open interval, each transition is a transverse tie of consecutive counts, and each winning count has a unique maximizing scale. Through \(\gamma=3/4\) the four-dimensional staircase has 461 transitions and ends at count 462. The five-dimensional staircase has 541 and ends at count 542. Their first transitions lie in \((0.4185590085,0.4185590086)\) and \((0.144975984197,0.144975984198)\), respectively. In every dimension \(d\ge6\) the one-level window is suboptimal for all \(0<\gamma<1\).
\end{abstract}

\section{How many levels realize the sharp constant?}

Consider \(H_{\kappa,\Lambda}=-\Delta-\kappa/|x|+\Lambda\) on \(L^2(\R^d)\), with \(\kappa,\Lambda>0\). Its Riesz mean \(\Tr(H_{\kappa,\Lambda})_-^\gamma\) sums powers of the absolute negative eigenvalues with multiplicity. The corresponding phase-space integral is
\[
 \mathcal P_{\gamma,d}(\kappa,\Lambda)
 =(2\pi)^{-d}\iint_{\R^d\times\R^d}
 (|\xi|^2-\kappa/|x|+\Lambda)_-^\gamma\dd x\dd\xi,
 \qquad v_-=\max(0,-v).
\]
For \(d\ge4\) and \(1\le\gamma<d/2\), Carvalho Corso, Weidl and Zeng proved that the semiclassical integral strictly exceeds the trace at each fixed charge and shift, with optimal comparison constant one \cite[Theorem~1.1 and Proposition~1.2]{CCWZ}. Frank, Helffer and Nicoleau identify one as the threshold in these dimensions and attribute failure below one to a companion work \cite[p.~1]{FHN}. Below the threshold we ask how many distinct energy levels contribute when the ratio is largest.

Write \(s=2\sqrt\Lambda/\kappa\). The dilation \(y=\sqrt\Lambda\,x\) gives \(H_{\kappa,\Lambda}\simeq\Lambda H_{2/s,1}\), and the trace and phase-space integral both acquire the factor \(\Lambda^\gamma\). Thus their ratio is a function of \(s\) alone. The sharp constant is
\begin{equation}\label{eq:ratio}
 L_d(\gamma)=\sup_{s>0} R_{d,\gamma}(s),\qquad
 R_{d,\gamma}(s)=\frac{\Tr(H_{2/s,1})_-^\gamma}{\mathcal P_{\gamma,d}(2/s,1)}.
\end{equation}
Put \(a=(d-1)/2\). The energies are \(1-[s(j+a)]^{-2}\), \(j=0,1,\dots\), so the number \(N_d(s)\) of distinct negative eigenvalues, even at a level crossing, is
\begin{equation}\label{eq:count}
 N_d(s)=\max\{0,\lceil s^{-1}-a\rceil\}.
\end{equation}

\begin{theorem}\label{thm:count}
Fix an integer \(d\ge4\). For every \(0<\gamma<1\), the supremum in \eqref{eq:ratio} is attained and \(L_d(\gamma)>1\). Put \(\ee=1-\gamma\) and let \(N=N_d(s_m)\) at any maximizing scale \(s_m\). As \(\ee\downarrow0\),
\begin{align}
 N&\sim e^{c_4}\left(\frac{3}{2\ee}\right)^{1/\ee}, &&d=4,\label{eq:N4}\\
 N&\sim e^{c_d}\left(\frac{(d-3)(d-1)}{d-4}\right)^{1/\ee}, &&d\ge5,\label{eq:Nd}
\end{align}
where, with \(\psi=\Gamma'/\Gamma\) and \(J=2\log 2+12\zeta'(-1)\),
\[
 c_4=J-\tfrac12,\qquad
 c_d=J+\tfrac12+\psi\big((d-4)/2\big)-\psi(2)\quad(d\ge5).
\]
\end{theorem}

The maximizing scales and the maximum excess have a common description. For \(p=1+\gamma=2-\ee\), define
\begin{align}
 A_\ee(\theta)&=2^{1-\ee}\zeta(-1+\ee,\theta),\qquad
 B_\ee=\max_{0\le\theta\le1} A_\ee(\theta),\label{eq:edge}\\
 D_d(\ee)&=\frac{(d-2)(d-3)(d-1)}{48}\,
 \Beta\big((d-4)/2+\ee,2-\ee\big),\qquad
 s_*^\ee=\frac{pB_\ee}{2D_d(\ee)}.\label{eq:scale}
\end{align}
Here \(\zeta(z,\theta)\) is the Hurwitz zeta function, with \(A_\ee(0)=A_\ee(1)\) by continuity, and \(\Beta\) is the beta function. Set \(P_{d,\gamma}=\tfrac12\Beta(d/2-\gamma,1+\gamma)\). We will prove
\begin{equation}\label{eq:peak}
 \frac{s_m}{s_*}\longrightarrow1,\qquad N_d(s_m)s_*\longrightarrow1,\qquad
 P_{d,\gamma}\big(L_d(\gamma)-1\big)\sim\frac{\ee B_\ee}{2}s_*^p
\end{equation}
for every choice of maximizing scale. A level window of index \(n\) consists of the scales with \(N_d(s)=n\). The same count equivalents hold for every index whose window supremum equals \(L_d(\gamma)\).

In three dimensions the corresponding threshold is \(2/3\) \cite{FHN}, and the level count there grows exponentially in \(1/(2-3\gamma)\) \cite{Pei}. The higher-dimensional multiplicity polynomial contains a second monomial. Its mean contribution has order \(-D_d(\ee)s^2\), which competes with an oscillation of order \(s^{2-\ee}\) at the last occupied level. For \(d\ge5\), \(D_d(\ee)\) has a finite positive limit. In dimension four it grows as \(1/(8\ee)\), and the lower end of the lattice contributes a compensating term. Keeping both terms allows us to decide which scales can have positive excess before locating the global maximum.

The equivalents in \eqref{eq:peak} allow many consecutive integers near \(1/s_*\). To distinguish them, write \(C_N(\gamma)=\sup_{s:\,N_d(s)=N}R_{d,\gamma}(s)\) at fixed \(d\), and call \(N\) a maximizing window when \(C_N(\gamma)=L_d(\gamma)\).

\begin{theorem}\label{thm:staircase}
For each fixed \(d\ge4\) there are an integer \(N_0(d)\) and strictly increasing thresholds \(\gamma_N\uparrow1\), \(N\ge N_0(d)\). At \(\gamma_N\) precisely the windows \(N,N+1\) maximize, and
\((C_{N+1}-C_N)'(\gamma_N)>0\). For \(\gamma_N<\gamma<\gamma_{N+1}\), the unique maximizing window is \(N+1\).

For \(d\ge5\), put \(L=\log((d-3)(d-1)/(d-4))\). As \(N\to\infty\),
\begin{equation}\label{eq:high-spacing}
 1-\gamma_N=\frac{L}{\log N-c_d}+O_d((\log N)^{-3}),
 \qquad \gamma_{N+1}-\gamma_N\sim\frac{L}{N(\log N)^2}.
\end{equation}
For \(d=4\), put \(T=\log N-c_4\) and \(U=W(3T/2)\), where \(W(x)e^{W(x)}=x\) with \(W(x)>0\) for \(x>0\). Then
\begin{align}
 1-\gamma_N&=\frac{U}{T}\big(1+O(U/T^2)\big),\label{eq:four-location}\\
 \gamma_{N+1}-\gamma_N&=\frac{U^2}{N T^2(1+U)}
                    \big(1+O(U/T^2)\big).\label{eq:four-spacing}
\end{align}
\end{theorem}

This asymptotic argument gives an existential index \(N_0(d)\). We adapt the comparison of adjacent windows used in dimension three \cite{PeiStair}. Independent shifts at the two endpoints of the spectral sum extend the window maximum to real indices. At fixed \(\gamma\), the difference between the maxima at indices \(x+1\) and \(x\) vanishes at a unique \(x=\nu(\gamma)\) near \(1/s_*(\gamma)\). The transition exponent solves \(\nu(\gamma_N)=N\), so \(N\sim1/s_*(\gamma_N)\). In dimension four the origin term gives \(\log\nu(\gamma)=\log(1/s_*(\gamma))-4\ee/9+O(\ee^2)\) relative to the exact center in \eqref{eq:scale}.

In dimensions four and five, Theorems~\ref{thm:complete-four} and~\ref{thm:complete-five} determine the maximizing count throughout \(0<\gamma<1\), from one to infinity in each dimension. The finite comparisons in Theorems~\ref{thm:finite-four} and~\ref{thm:finite-five} follow the first 461 and 541 adjacent crossings, respectively, through \(\gamma=3/4\). Their quadrature bounds use the half-integer spectral lattice in dimension four and the integer lattice in dimension five. Beyond \(3/4\) the corresponding endpoint expansions localize the maximizing scales, and derivative bounds order all subsequent crossings. In each dimension six and higher, Section~\ref{sec:first-transition} excludes a one-level optimum throughout \(0<\gamma<1\). There the starting index for the eventual staircase remains existential.

\section{The spectral sum and its endpoint corrections}

The exact multiplicities and semiclassical integral are given in \cite[\S\S2.1--2.2]{CCWZ}, see also \cite[\S2.5]{FHN}. For \(k=j+a\), the multiplicity is
\[
 \frac{(j+d-2)!(2j+d-1)}{(d-1)!\,j!}
 =\frac{2}{(d-1)!}\,k\prod_{i=1}^{d-2}(k+i-a)
 =\frac{2}{(d-1)!}\sum_{\ell=0}^{\lfloor(d-2)/2\rfloor} m_\ell k^{d-1-2\ell}.
\]
The offsets \(i-a\) occur in opposite pairs, so \(m_0=1\) and \(m_1=-\tfrac12\sum_i(i-a)^2=-(d-2)(d-3)(d-1)/24\). Multiply the numerator and denominator of \(R_{d,\gamma}(s)\) by \((d-1)!s^d/2\). Formula (2.7) of \cite{CCWZ} gives the denominator \(P_{d,\gamma}\). The numerator becomes
\begin{equation}\label{eq:sum}
 T_{d,\gamma}(s)=\sum_\ell m_\ell s^{2\ell} Q_s f_\ell,\qquad
 Q_s f=s\sum_{j\ge0} f(s(j+a)),\qquad
 f_\ell(u)=u^{d-1-2\ell-2\gamma}(1-u^2)^\gamma
\end{equation}
on \(0<u<1\), with \(f_\ell=0\) elsewhere. In particular, \(P_{d,\gamma}=\int_0^1 f_0\). Write \(E_{d,\gamma}(s)=T_{d,\gamma}(s)-P_{d,\gamma}\).

\begin{proposition}\label{prop:expansion}
Let \(\theta=\{s^{-1}-a\}\), with \(\theta=1\) at an integer. Uniformly for \(0<\ee\le1/4\) as \(s\downarrow0\),
\begin{equation}\label{eq:expansion}
 E_{d,\gamma}(s)=s^p A_\ee(\theta)-D_d(\ee)s^2
 +\begin{cases}h_\ee s^{2+2\ee},& d=4,\\0,&d\ge5,\end{cases}
 +O_d(s^{3-\ee}),
\end{equation}
where in dimension four
\begin{equation}\label{eq:poles}
 h_\ee=\zeta(-1-2\ee,3/2)-\tfrac14\zeta(1-2\ee,3/2),\qquad
 D_4(\ee)=\frac{\pi(1-\ee)}{8\sin(\pi\ee)}.
\end{equation}
Both coefficients in \eqref{eq:poles} are \(1/(8\ee)+O(1)\). For each fixed \(0<\ee<1\), the same expansion holds with a remainder constant depending on \(d\) and \(\ee\).
\end{proposition}

\begin{lemma}\label{lem:power}
Let \(\chi\) be smooth, equal to one on \([0,1/4]\) and zero on \([1/3,\infty)\). For \(F(u)=u^r\chi(u)\), \(-1<r\le2\) and \(0<b\le3/2\),
\[
 s\sum_{j\ge0}F(s(j+b))=\int_0^\infty F(u)\dd u+s^{1+r}\zeta(-r,b)+O_\chi(s^4),
\]
uniformly in \(r,b\) for \(0<s\le1/32\). The formula also holds for each fixed \(2<r<3\).
\end{lemma}
\begin{proof}
Split at the first mesh point \(c=s(M+b)\ge1/8\), so \(c\le1/8+s\). The sum over the first \(M\) nodes is \(s^{1+r}[\zeta(-r,b)-\zeta(-r,c/s)]\). Euler--Maclaurin summation gives, with \(q=c/s\),
\[
 \zeta(-r,q)=-\frac{q^{1+r}}{1+r}+\frac{q^r}{2}-\frac{rq^{r-1}}{12}+O(q^{r-3}).
\]
Indeed, the fourth Bernoulli term is \(O(q^{r-3})\), and the remainder integral is bounded by a constant times \(\int_q^\infty x^{r-4}\dd x=q^{r-3}/(3-r)\). The derivative factors are bounded for \(-1<r\le2\). Continuation from the convergent half-plane justifies the formula for \(r<3\). The first term supplies the full integral to \(c\), including its pole as \(r\downarrow-1\). On the smooth tail Euler--Maclaurin gives \(\int_c^\infty F+sF(c)/2-s^2 F'(c)/12+O_\chi(s^4)\). The derivatives on \([c,\infty)\) are uniformly bounded with fixed support, and the two endpoint terms cancel those of the initial sum.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:expansion}]
Write \(r=d-3+2\ee\) for the power of \(u\) in \(f_0\). At the upper endpoint put \(t=1-u\) and subtract
\[
 2^\gamma\big[t^\gamma-(r+\gamma/2)t^{1+\gamma}\big]\chi(t).
\]
These are the first two powers of \(t^\gamma(1-t)^r(2-t)^\gamma\). For small \(s\), reflection at one gives the grid \(s(j+\theta)\), \(j\ge0\), on the support of the cutoff. An endpoint node at \(t=0\) has zero weight. Lemma~\ref{lem:power} gives \(s^pA_\ee(\theta)\) for the first quadrature correction. The second is \(O_d(s^{2+\gamma})\) uniformly down to \(\theta=0\), by \(\zeta(-\nu,\theta)=\theta^\nu+\zeta(-\nu,1+\theta)\) for \(\nu=1+\gamma\).

For \(d=4\) also subtract \(u^{1+2\ee}\chi(u)\) from \(f_0\) at zero, obtaining the correction \(s^{2+2\ee}\zeta(-1-2\ee,3/2)\) by Lemma~\ref{lem:power}. In every dimension the residual and its first two derivatives vanish at both ends. Its third derivative has uniformly bounded \(L^1\)-norm. Near one the residual is \(t^{2+\gamma}\) times a uniformly smooth factor. At zero in dimension four the residual is \(u^{3+2\ee}\) times such a factor. For \(d\ge5\), write \(f_0=u^r+O_d(u^{r+2})\) near zero, with three derivatives of the remainder bounded by the corresponding differentiated powers. Even for \(d=5\), where \(r\downarrow2\), the integral of the principal third derivative on \((0,b)\) equals \(r(r-1)b^{r-2}\) for \(0<b<1/4\). The factor \(r-2\) in that derivative gives uniformity.

The zero extension of the residual \(F\) thus has whole-lattice quadrature error at most \(C s^3\|F'''\|_1\), by Euler--Maclaurin with the third periodic Bernoulli polynomial. Restricting to \(j\ge0\) omits \(O_d(1)\) positive nodes of size \(O_d(s)\). Their weighted contribution is \(O_d(s^{1+r})\) for \(d\ge5\), while in dimension four the only omitted node is \(s/2\) and costs \(O(s^{4+2\ee})\).

For \(d\ge5\), \(f_1\) is unimodal, bounded by one, and has lower-end power \(d-5+2\ee\ge0\). Its variation is at most two, so \(Q_s f_1=\int_0^1 f_1+O_d(s)\), including the omitted nodes. Direct integration gives \(-m_1\int_0^1 f_1=D_d(\ee)\). For \(\ell\ge2\) all lower-end powers are at least \(-1\), giving \(Q_s f_\ell=O_d(1+\log(1/s))\) by comparison with the harmonic sum on the nodes \(s(j+a)<1\). Their combined contribution is \(O_d(s^4(1+\log(1/s)))\).

For \(d=4\) there is just one lower monomial, with \(m_1=-1/4\) and lower-end power \(-1+2\ee\). Subtract \(u^{-1+2\ee}\chi(u)\) from \(f_1\). The residual has uniformly bounded variation since its derivative is \(O(u^{2\ee})\) at zero and \(O(t^{\gamma-1})\) at one. Its quadrature error is \(O(s)\). Using Lemma~\ref{lem:power} on the subtracted term gives
\[
 Q_s f_1=\tfrac12\Beta(\ee,2-\ee)+\zeta(1-2\ee,3/2)s^{2\ee}+O(s).
\]
Together with the origin correction from \(f_0\), this proves \eqref{eq:expansion}. The beta reflection identity gives \(D_4(\ee)\) in \eqref{eq:poles}, and the Hurwitz zeta has residue one at its pole. For fixed \(1/4<\ee<1\), the same bounds hold with exponent-dependent constants, using \(1+2\ee<3\) in dimension four.
\end{proof}

\section{Localization of all maximizing scales}

\begin{proof}[Proof of Theorem~\ref{thm:count} and \eqref{eq:peak}]
The phase function in \eqref{eq:edge} has mean zero, by integrating the derivative of \(\zeta(-1-\gamma,\theta)/(1+\gamma)\) and using its equal endpoint values. It is strictly concave on \((0,1)\), since \(\partial_\theta^2\zeta(-\gamma,\theta)=-\gamma(1-\gamma)\zeta(2-\gamma,\theta)<0\). Hence \(B_\ee>0\). For fixed \(\ee>0\), take \(s\downarrow0\) on a sequence with maximizing phase. In \eqref{eq:expansion} the term \(B_\ee s^{2-\ee}\) dominates. The excess is therefore positive somewhere, tends to zero as \(s\downarrow0\), and is constant negative for \(s\ge1/a\). On any compact positive interval only finitely many levels contribute, and the sum is continuous, including at thresholds. A positive maximum is attained. By \cite[Proposition~1.2]{CCWZ}, \(E_{d,1}(s)<0\) at every \(s>0\). In dimension four that bound reads \(T_{4,1}(s)\le(1/4-s^2/4)_+\), with \(P_{4,1}=1/4\). Joint continuity in \((s,\gamma)\) now excludes every compact subinterval of \((0,1/a]\) as \(\ee\downarrow0\). Thus every maximizing scale tends to zero.

\paragraph{Which small scales can have positive excess?}
By the Hurwitz shift identity, \(A_\ee\to A_0\) uniformly on the phase interval. The Bernoulli polynomial identity gives \(A_0(\theta)=-(\theta^2-\theta+1/6)\), whence \(B_0=1/12\). For \(d\ge5\), direct evaluation of \eqref{eq:scale} gives
\[
 \frac{D_d(0)}{B_0}=\frac{(d-3)(d-1)}{d-4}>1.
\]
At a maximizing scale, positivity in \eqref{eq:expansion} implies \(B_\ee s_m^{-\ee}\ge D_d(\ee)-O_d(s_m^{1-\ee})\). It follows that \(s_m\le e^{-b_d/\ee}\) for some \(b_d>0\) and all sufficiently small \(\ee\). The definition of \(s_*\) gives this bound there as well, upon decreasing \(b_d\) if necessary.

In dimension four, first consider any sequence of positive excess with \(s\to0\), \(\ee\to0\). If \(z=\ee\log(1/s)\) stays bounded by \(M\) on a subsequence, the paired terms in \eqref{eq:expansion} give
\[
 \frac{E_{4,\gamma}(s)}{s^2}=A_\ee(\theta)e^z-\frac{1-e^{-2z}}{8\ee}+O(1).
\]
The first term stays bounded, whereas \((1-e^{-2z})/(8\ee)\ge e^{-2M}\log(1/s)/4\). This contradicts positivity. Consequently \(v=s^\ee\to0\), and the same expansion implies
\[
 B_\ee/v\ge D_4(\ee)-h_\ee v^2-O(s^{1-\ee})=(1+o(1))/(8\ee).
\]
In particular \(s_m^\ee=O(\ee)\) uniformly among maximizers, since the argument applies to every maximizing sequence. Also \(s_*^\ee\sim 2\ee/3\) by \eqref{eq:scale}.

\paragraph{Comparison with a smooth envelope.}
For \(B>0\) write \(V_B(s)=s^p(B-D_d(\ee)s^\ee)\). Its unique maximizer satisfies \(s_B^\ee=pB/(2D_d(\ee))\), and \(V_B(s_B)=\ee B s_B^p/2\). In particular \(s_{B_\ee}=s_*\). For \(y=\log(s/s_B)\) the exact quotient satisfies
\begin{equation}\label{eq:gap}
 \frac{V_B(s)}{V_B(s_B)}=e^{py}\left(1-\frac p\ee(e^{\ee y}-1)\right)
 \le e^{py}(1-py).
\end{equation}
For any \(\delta>0\) the right side stays uniformly below one when \(|y|\ge\delta\) and \(7/4\le p\le2\).

On the ranges just obtained for \(s_m\) and \(s_*\), the error after subtracting \(A_\ee(\theta)-D_d(\ee)s^\ee\) from \(E_{d,\gamma}(s)/s^p\) is \(O_d(\ee^2)\). For \(d\ge5\) it is \(O_d(s)\), exponentially small. For \(d=4\) its size is bounded by \(|h_\ee|s^{3\ee}+O(s)=O(\ee^2)\) wherever \(s^\ee\le C\ee\) for fixed \(C\). These estimates hold also for \(s/s_*\to1\).

Choose a maximizing phase \(\theta_\ee\), and take \(s'=1/(a+n+\theta_\ee)\) with \(n\) the nearest integer to \(s_*^{-1}-a-\theta_\ee\). Then \(s'/s_*=1+O(s_*)\), and the equality in \eqref{eq:gap} gives \(V_{B_\ee}(s')/V_{B_\ee}(s_*)\to1\). At this phase the error in the excess is \(O_d(\ee^2 s'^p)=o(V_{B_\ee}(s_*))\). At every global maximizer we have \(E_{d,\gamma}(s_m)\le V_{B^+}(s_m)\) with \(B^+=B_\ee+K_d\ee^2\) for a fixed, sufficiently large \(K_d\). Since \(B_\ee\to1/12\),
\[
 \frac{s_{B^+}}{s_*}=(B^+/B_\ee)^{1/\ee}\longrightarrow1,\qquad
 \frac{V_{B^+}(s_{B^+})}{V_{B_\ee}(s_*)}=(B^+/B_\ee)^{2/\ee}\longrightarrow1.
\]
The test at \(s'\) forces \(V_{B^+}(s_m)/V_{B^+}(s_{B^+})\to1\). The strict gap in \eqref{eq:gap} now gives \(s_m/s_{B^+}\to1\) and hence \(s_m/s_*\to1\). The same bounds give \(E_{d,\gamma}(s_m)\sim\ee B_\ee s_*^p/2\). By \eqref{eq:count}, \(N_d(s_m)=1/s_m+O_d(1)\). A level window attaining the supremum contains a maximizer in its closure, and adjacent labels at a threshold differ by one. This proves \eqref{eq:peak} for all the asserted counts.

\paragraph{The multiplicative prefactors.}
The limiting phase polynomial has its unique maximum at \(1/2\), with second derivative \(-2\). Uniform convergence and the implicit function theorem there give a smooth maximizing phase near \(\ee=0\). Since \(\partial_\theta A_\ee\) vanishes at this phase, differentiating the maximal value and using \(\zeta(w,1/2)=(2^w-1)\zeta(w)\) gives
\[
 (\log B_\ee)'_{\ee=0}=-\log 2+\frac{\zeta'(-1,1/2)}{\zeta(-1,1/2)}=-J,
\]
where the prime on the Hurwitz zeta refers to its first argument. Equation \eqref{eq:peak} yields \(\log N=\ee^{-1}\log(2D_d(\ee)/(pB_\ee))+o(1)\). For \(d\ge5\), the derivative of \(\log D_d\) at zero is \(\psi((d-4)/2)-\psi(2)\). For \(d=4\), \(D_4(\ee)=(1-\ee+O(\ee^2))/(8\ee)\). Substitution gives \eqref{eq:N4} and \eqref{eq:Nd}.
\end{proof}

\section{Interpolation of a level window}\label{sec:interpolate}

Consecutive integer windows near \(1/s_*\) have almost the same maximum. A bound on the values in \eqref{eq:expansion} alone loses their ordering. We construct an interpolation whose derivatives can be estimated before taking differences. In this section \(d\) is fixed and \(0<\ee\le1/8\). Write \(B=B_\ee,\ D=D_d(\ee)\). Use \(h=h_\ee\) from \eqref{eq:poles} in dimension four and \(h=0\) for \(d\ge5\).

\paragraph{Two endpoint shifts.}
Choose a smooth cutoff \(\chi=1\) on \([0,1/3]\) and zero on \([2/3,\infty)\). For each \(f_\ell\) in \eqref{eq:sum} set
\[
 L_\ell(x)=\chi(x)f_\ell(x),\qquad U_\ell(y)=(1-\chi(1-y))f_\ell(1-y),
 \qquad S_b G=s\sum_{j\ge0}G(s(j+b)).
\]
Both pieces have support in \([0,2/3]\). In particular \(U_\ell(0)=0\). Define
\begin{equation}\label{eq:continued-sum}
 \mathcal Q_\ell(s,\theta)=S_a L_\ell+S_{1+\theta}U_\ell+sU_\ell(s\theta),
 \qquad
 \mathcal E=\sum_\ell m_\ell s^{2\ell}\mathcal Q_\ell-P_{d,\gamma}.
\end{equation}
For real \(n>0\) take \(0\le\theta\le1\) and \(s=(n+a-1+\theta)^{-1}\). At all sufficiently large integers \(n=N\) this represents the physical sum on the full closed window. Indeed, for \(0<\theta<1\) the \(N\) occupied nodes have reflected distances \(s(j+\theta)\), \(0\le j<N\). The next reflected node is \(1-s(a-1)>2/3\), beyond the support of \(U_\ell\). At either endpoint a node crossing the energy threshold has zero weight, and the identity extends by continuity.

\begin{lemma}\label{lem:derivative-remainder}
For independent \(s,\theta\), the continued excess has the expansion
\[
 \mathcal E(s,\theta,\ee)=s^p A_\ee(\theta)-Ds^2+hs^{2+2\ee}
             +\mathcal R(s,\theta,\ee).
\]
For every compact interval \(I\subset(0,1)\) and each fixed collection of nonnegative derivative orders,
\begin{equation}\label{eq:derivative-remainder}
 \big|(s\partial_s)^i\partial_\theta^j\partial_\ee^k\mathcal R\big|
 \le C_{d,I,i,j,k}\,s^{5/2}\qquad(\theta\in I)
\end{equation}
as \(s\downarrow0\), uniformly in \(\ee\). For \(j=0\) this estimate holds on \([0,1]\).
\end{lemma}
\begin{proof}
For \(b=a\) or \(1+\theta\), Mellin inversion gives
\[
 S_bG=\frac{1}{2\pi i}\int_{\Re z=2}
       s^{1-z}\zeta(z,b)\widehat G(z)\dd z,\qquad
 \widehat G(z)=\int_0^\infty x^{z-1}G(x)\dd x .
\]
The initial line gives absolute summability even for the smallest lower-end power, \(-1+2\ee\). A term \(c x^\alpha\) at zero gives a pole of \(\widehat G\) with residue \(c\) at \(z=-\alpha\). To see the bounds under continuation, subtract the first Taylor powers times a smooth cutoff \(\rho=1\) near zero. The continued transform of \(x^\alpha\rho(x)\) is \(-\int x^{z+\alpha}\rho'(x)\dd x/(z+\alpha)\). The numerator decays rapidly in \(|\Im z|\) by integration by parts in \(\log x\). Subtracting enough powers gives the same rapid decay for the residual on the lines used below, also after any fixed number of \(\ee\)-derivatives, which insert powers of \(\log x\). Euler--Maclaurin gives polynomial growth for \(\zeta(z,b)\) on these strips away from its pole, uniformly for the indicated shifts. Shift derivatives have the same property by \(\partial_b^j\zeta(z,b)=(-1)^j(z)_j\zeta(z+j,b)\), where \((z)_j=z(z+1)\cdots(z+j-1)\) and removable poles are filled in. These estimates justify the contour moves and differentiation, with each \(s\partial_s\) inserting \(1-z\).

For \(\ell=0\), move both lines to \(\Re z=-3/2\). The zeta pole contributes the integrals of both pieces. At the upper end \(U_0(y)=2^\gamma y^\gamma+O_d(y^{\gamma+1})\). Its leading residue combines with the nearest node through \(\zeta(-\gamma,1+\theta)+\theta^\gamma=\zeta(-\gamma,\theta)\), giving \(s^p A_\ee(\theta)\). The nearest-node remainder is \(O_d((s\theta)^{1+\gamma}s)\), with smooth Taylor factor. Its indicated derivatives obey \eqref{eq:derivative-remainder} since \(2+\gamma\ge23/8\), and \(\theta^{1+\gamma}|\log\theta|^k\) is bounded when \(j=0\). At \(\theta=0\) the isolated node and its scale and exponent derivatives vanish. At the lower end in \(d\ge5\) the leading power is at least two, so there is no further residue. In \(d=4\) the power \(1+2\ee\) contributes \(s^{2+2\ee}\zeta(-1-2\ee,a)\). Subsequent lower-end powers advance by two. The remainders on the new lines are \(O_d(s^{5/2})\).

For \(\ell=1,\ d\ge5\), both leading powers are nonnegative. Moving to \(\Re z=1/2\) gives the two integrals with \(O_d(s^{1/2})\) remainder before weighting by \(m_1s^2\). The separated nearest node costs \(O_d(s^{1+\gamma})\) before weighting. These estimates, allowing logarithms for exponent derivatives of the nearest node, give \eqref{eq:derivative-remainder}. For \(\ell\ge2\) the same contour bounds the upper piece. On the lower support,
\[
 |(x\partial_x)^i\partial_\ee^k L_\ell(x)|
 \le C_{d,i,k}\,x^{-1}(1+|\log x|)^k .
\]
Summing from \(x=as\) bounds the corresponding differentiated lattice sum by \(O_d((1+|\log s|)^{k+1})\). Its weight is \(O_d(s^4)\) and it is independent of \(\theta\).

For \(\ell=1,\ d=4\), move both lines to \(\Re z=0\). The lower power \(x^{-1+2\ee}\) contributes \(s^{2\ee}\zeta(1-2\ee,a)\) in addition to its integral. The upper end contributes its integral. Both the pole at one and the pole at \(1-2\ee\) have now been removed before estimating the contour, which is separated from both uniformly. With \(m_1=-1/4\) the two integrals give \(-Ds^2\), and the origin residues give precisely \(hs^{2+2\ee}\) after adding the \(\ell=0\) residue. The contour remainders cost \(O(s^3)\) after weighting, and the separated nearest node is of higher order. The same contour bounds hold after the indicated derivatives. This proves the lemma.
\end{proof}

\paragraph{Maximization over phase.}
Write \(t=\log n,\ v=e^{-\ee t}\) and \(q=1+(a-1+\theta)e^{-t}\), so \(s=e^{-t}/q\). To control exponent derivatives even at the pole, put \(\lambda=\ee\) for \(d=4\), and \(\lambda=1\) for \(d\ge5\). Temporarily let \(w=v/\lambda\) vary independently in a compact subinterval of \((0,\infty)\). By Lemma~\ref{lem:derivative-remainder}, the scaled excess \(n^p\mathcal E\) on the curve \(w=v/\lambda\) is the restriction of
\[
 q^{-p}A_\ee(\theta)-(\lambda D)wq^{-2}
   +(\lambda^3 h)w^3 q^{-(2+2\ee)}
   +n^p\mathcal R(e^{-t}/q,\theta,\ee).
\]
The coefficients \(\lambda D,\lambda^3h\) extend smoothly to \(\ee=0\) by \eqref{eq:scale} and \eqref{eq:poles}. Replacing the powers of \(q\) by one and dropping the last term incurs an error \(r_0=O_d(e^{-t/3})\), uniformly in all phases for large \(t\). Inside any fixed compact phase interval the same estimate holds after any fixed number of \(t,w,\ee,\theta\) derivatives. Indeed the factors \(q^{-\alpha}-1\) gain \(e^{-t}\), and \(n^p\mathcal R\) gains \(e^{-t/2}\), with fixed powers of \(1+t\) from exponent derivatives.

The phase function \(A_\ee\) converges uniformly to \(-B_2(\theta)\), where \(B_2(\theta)=\theta^2-\theta+1/6\). Outside a fixed interior neighborhood of \(1/2\) there is a uniform gap below its maximum. Inside that neighborhood \(\partial_\theta^2 A_\ee\to-2\) uniformly. Thus the perturbed phase maximum is unique, interior and smooth for large \(t\) and small \(\ee\). Its error and the parameter derivatives of that error remain \(O_d(e^{-t/3})\). Indeed insert \(\tau r_0\) for \(0\le\tau\le1\): the gap and curvature persist, and implicit differentiation gives bounded derivatives of the maximizing phase in the free parameters. Differentiation of the maximum with respect to \(\tau\) evaluates \(r_0\) at that phase. Integrating in \(\tau\) gives the bound with all the stated derivatives.

Consequently the window maximum \(M(n,\gamma)=\max_\theta\mathcal E((n+a-1+\theta)^{-1},\theta,\ee)\) satisfies
\begin{equation}\label{eq:optimized}
 M=n^{-p}\{B-Dv+hv^3+r(t,v/\lambda,\ee)\},
 \qquad r=O_d(e^{-t/3})
\end{equation}
with the same derivative bounds in the independent arguments of \(r\). For large integer \(N\), \(M(N,\gamma)=P_{d,\gamma}(C_N(\gamma)-1)\). We use \eqref{eq:optimized} near \(t_*=\log(1/s_*)\). There \(w\) stays in a compact subset of \((0,\infty)\): for \(|t-t_*|\le1/10\) its limit is \(2/3\) in \(d=4\), and \(B_0/D_d(0)>0\) in \(d\ge5\). On this set the derivatives of \(v/\lambda\) grow at most polynomially in \(t,1/\ee\), and \(1/\ee=O_d(t)\). Hence after restriction to the physical curve, the error and any fixed number of its \(t,\ee\)-derivatives are \(O_d(e^{-ct})\) for any fixed \(c<1/3\), \(c>0\).

\section{Adjacent transitions and their spacing}

\begin{proof}[Proof of Theorem~\ref{thm:staircase}]
Let \(y=t-t_*\) and work on \(|y|\le1/10\). By \eqref{eq:peak} every globally maximizing integer lies in \(|y|<1/20\) for \(\ee\) sufficiently small. We first locate the change of sign of the adjacent difference throughout this range.

\paragraph{A zero of the adjacent difference.}
Set \(F=n^{p+1}M_n\). From \eqref{eq:optimized}, since \(p+\ee=2\),
\begin{equation}\label{eq:force}
 F=F_0+O_d(e^{-ct}),\qquad F_0=-pB+2Dv-(2+2\ee)hv^3 .
\end{equation}
The error retains the differentiated bounds above. The identity \(2Dv=pBe^{-\ee y}\) and the estimate \(hv^3=O_d(\ee^2)\) on this interval give
\[
 F=pB(e^{-\ee y}-1)+O_d(\ee^2),\qquad
 F_t=-pB\ee e^{-\ee y}+O_d(\ee^3).
\]
For \(\gamma\)-derivatives hold \(n\) fixed. In \(d\ge5\), smoothness of \(D,B\) gives \(F_\gamma=2Dv\,t+O_d(1)\). In dimension four, \(D'/D=-1/\ee+O(1)\) with prime denoting \(\partial_\ee\). Also \(\partial_\ee(hv^3)=O(\ee+\ee^2t)\). Thus \(F_\gamma=2Dv(t+1/\ee+O(1))+O(1+\ee^2t)\) in \(d=4\), where \(\ee t\sim\log(1/\ee)\to\infty\). In both cases differentiation of \(M_n=n^{-p-1}F\) yields, uniformly for \(|y|\le1/10\),
\begin{align}
 \frac{n^{p+2}M_{nn}}{pB\ee}
 &=\frac{F_t-(p+1)F}{pB\ee}=-1+(p+1)y+o(1),\label{eq:curvature}\\
 \frac{n^{p+1}M_{n\gamma}}{pBt}
 &=\frac{F_\gamma-tF}{pBt}=1+o(1).\label{eq:cross-derivative}
\end{align}
It follows that \(M_{nn}<0<M_{n\gamma}\). The signs of \(F\) at \(y=-1/10,1/10\) are positive and negative, respectively. Hence \(M\) has a unique real maximum \(m\) on this interval, and \(\log m=t_*+O_d(\ee)\).

For real \(x\) with \([x,x+1]\) in the interval in the \(n\)-variable, put
\[
 \Delta(x,\gamma)=M(x+1,\gamma)-M(x,\gamma)=\int_0^1 M_n(x+u,\gamma)\dd u.
\]
Equations \eqref{eq:curvature}--\eqref{eq:cross-derivative} imply \(\Delta_x<0<\Delta_\gamma\). At \(x=m-1\) the difference is positive, and at \(x=m\) it is negative. Its unique zero \(\nu(\gamma)\in(m-1,m)\) is therefore smooth and strictly increasing with \(\nu'=-\Delta_\gamma/\Delta_x>0\), and \(\nu\to\infty\) as \(\gamma\uparrow1\).

By \eqref{eq:peak}, every globally winning window and the integers nearest \(\nu\) lie in the inner interval \(|y|<1/20\). Between those integers all the adjacent differences have the sign of \(\nu-N\). It follows that \(\lceil\nu\rceil\) wins uniquely if \(\nu\) is nonintegral, and precisely \(N,N+1\) win if \(\nu=N\). Since \(\nu\) increases continuously to infinity on an interval ending at one, every sufficiently large integer is crossed exactly once there. Put \(\gamma_N=\nu^{-1}(N)\). At the tie, differentiation of \(P_{d,\gamma}(C_{N+1}-C_N)=\Delta(N,\gamma)\) gives \((C_{N+1}-C_N)'=\Delta_\gamma/P_{d,\gamma}>0\).

\paragraph{Dimensions five and higher.}
Here \(h=0\) and \(t_*\sim L/\ee\). Equation \eqref{eq:force} at \(m\) improves the displacement to \(\log m-t_*=O_d(e^{-ct_*}/\ee)\). Since \(m-\nu<1\) and \(\log(2D/(pB))=L+c_d\ee+O_d(\ee^2)\) by smoothness and the calculation following \eqref{eq:gap},
\[
 \log\nu=L/\ee+c_d+O_d(\ee).
\]
At \(\nu=N\) this gives the first formula in \eqref{eq:high-spacing}. For \(n\in[\nu,\nu+1]\) we have \(y=o(1)\) and \(n/\nu\to1\) uniformly. Integrating \eqref{eq:curvature} and \eqref{eq:cross-derivative} there gives \(\nu'(\gamma)\sim\nu\log\nu/\ee\). Hence \((\nu^{-1})'(x)\sim L/[x(\log x)^2]\), which gives the second formula by integration on \([N,N+1]\).

\paragraph{Dimension four.}
For the sharper spacing, keep both the origin residue in \(F_0\) and the derivative of \(D\). Put \(v_*=pB/(2D)\) and \(k=(2+2\ee)hv_*^3/(pB)\). The equation \(F_0=0\) near \(t_*\) reduces to \(u-ku^3=1\) with \(v=v_*u\). Since \(\ee D,\ee h\to1/8\), \(v_*\sim2\ee/3\), and \(B_0=1/12\), we have \(k=4\ee^2/9+O(\ee^3)\), with a smooth Taylor remainder. The root near one is smooth and \(u=1+k+O(k^2)\). Thus the zero of \(F_0\) is at
\begin{equation}\label{eq:center-shift}
 t_c=-\ee^{-1}\log(v_*u)=t_*-\tfrac49\ee+O(\ee^2).
\end{equation}
At \(m\) the value of \(F_0\) is \(O(e^{-ct_*})\), and \(-\partial_t F_0\asymp\ee\) throughout \(|y|\le1/10\) by \eqref{eq:force}. Hence \(|\log m-t_c|=O(e^{-ct_c}/\ee)\). On \([\nu,\nu+1]\), the bound \(m-1<\nu<m\) now gives \(\log n=t_c+O(e^{-c't_c})\) for any fixed \(0<c'<c<1/3\).

Set \(\ell=\log((3/2)/\ee)\). From the smoothness of \(\log(2\ee D/(pB))\), its value \(\log(3/2)\) and derivative \(c_4\) at zero, and the smooth expansion for \(\log u\), it follows that
\begin{equation}\label{eq:four-center-derivative}
 t_c=\ell/\ee+c_4+\ee b(\ee),\qquad
 t_c'=-(1+\ell)/\ee^2+O(1),
\end{equation}
where \(b\) is smooth near zero. We may differentiate the position of the transition to exponential relative accuracy. Indeed \(F_{0,\ee}(t_c,\ee)=-F_{0,t}(t_c,\ee)t_c'\). On \([\nu,\nu+1]\), replace \(F,F_t,F_\ee\) by \(0,F_{0,t}(t_c,\ee),F_{0,\ee}(t_c,\ee)\), respectively, with exponentially small absolute errors. This follows from \eqref{eq:force}, the bound on \(\log n-t_c\), and the polynomial growth in \(t_c\) of the required derivatives of the explicit \(F_0\). The last two leading terms have magnitudes comparable to \(\ee,t_c\). In the formulas for \(M_{nn}\) and \(M_{n\gamma}\) on the left of \eqref{eq:curvature}--\eqref{eq:cross-derivative}, the powers of \(n\) differ from the same powers of \(\nu\) by a relative \(O(1/\nu)\). Inserting the replacements in the integrals for \(-\Delta_\gamma/\Delta_x\) therefore gives
\begin{equation}\label{eq:index-derivative}
 \nu'(\gamma)=-\nu\,t_c'(\ee)\big(1+O(e^{-c_0t_c})\big)
\end{equation}
for some \(c_0>0\).

Take \(z=\nu(\gamma)\), \(T=\log z-c_4\), and \(U=W(3T/2)\). We have \(T=\ell/\ee+O(\ee)\), while \(\ee_0=U/T\) solves \(T=\log((3/2)/\ee_0)/\ee_0\) exactly. Monotonicity and comparison at fixed relative perturbations of \(\ee\) give \(\ee_0/\ee\to1\). The derivative of \(\log((3/2)/\ee)/\ee\) then gives \(|\ee-\ee_0|=O(\ee^3/(1+\ell))\) by the mean value theorem. The relative error is \(O(U/T^2)\), proving \eqref{eq:four-location} at \(z=N\). By \eqref{eq:four-center-derivative}--\eqref{eq:index-derivative}, the inverse derivative is \(\ee^2/[z(1+\ell)]\) to that same relative accuracy. Inserting \(\ee_0=U/T\) gives \(U^2/[zT^2(1+U)]\) with relative error \(O(U/T^2)\). The explicit factor varies by relative \(O(1/N)\) on \(N\le z\le N+1\), using \(W'(x)=W(x)/(x(1+W(x)))\). Integration proves \eqref{eq:four-spacing}.
\end{proof}

\section{When can one level maximize?}\label{sec:first-transition}

For any \(d\ge4\), put \(b=d/2,\ a=(d-1)/2,\ e_j=(j+a)^{-2}\) and \(t=s^2\). With the multiplicities \(\mu_j\) of Section~2, the ratio equals \((d-1)!\,F_\gamma(t)/(2P_{d,\gamma})\), where
\[
 F_\gamma(t)=t^{b-\gamma}\sum_{j\ge0}\mu_j(e_j-t)_+^\gamma .
\]
Window \(N\) is \([e_N,e_{N-1})\), and its supremum is the maximum over the closure by continuity. Write \(\beta=\gamma/b,\ r_j=e_j/e_0\). In window one the unique maximal value of \(F_\gamma\) and the corresponding sharp window ratio are
\begin{equation}\label{eq:first-value}
 m_\gamma=e_0^b(1-\beta)^{b-\gamma}\beta^\gamma,\qquad
 C_1(\gamma)=\frac{(d-1)!\,m_\gamma}{2P_{d,\gamma}} .
\end{equation}
Indeed the one-term maximum occurs at \(t=(1-\beta)e_0\), strictly inside this window for \(0<\gamma<1\), since \(r_1=((d-1)/(d+1))^2<1-2/d<1-\beta\).

Use the substitution of \cite{FHN,Pei}, now with \(t=(1-\beta)e_0x\). Dividing the ratio at this scale by \(C_1\) gives
\begin{equation}\label{eq:first-monotone}
 Q_\gamma(x)=F_\gamma(t)/m_\gamma
 =x^b\sum_{j\ge0}\mu_j\big(1+(r_j/x-1)/\beta\big)_+^\gamma .
\end{equation}
At fixed \(x>0\), each term is nondecreasing for \(0<\gamma<1\). On the positive branch the logarithmic derivative of \((1+c/\gamma)^\gamma\) is \(\log(1+u)-u/(1+u)\ge0\), with \(u=c/\gamma\). Equality requires \(c=0\). A term initially zero can only become positive as \(\gamma\) increases. If two distinct levels contribute, at least one has \(r_j\ne x\), so \(Q_\gamma(x)\) increases strictly there. The union of the closures of the windows \(N\ge n\) corresponds to \(0<x\le r_{n-1}/(1-\beta)\). This interval expands as \(\gamma\) increases. An upper bound on the entire region at a single exponent therefore holds at every smaller positive exponent.

\subsection{The first transition in dimension four}

In dimension four the first two windows can be distinguished throughout the interval ending at \(\gamma=21/50\), well before the asymptotic regime of Theorem~\ref{thm:staircase}. Write \(C_N=C_N(\gamma)\) for the supremum of the ratio on window \(N\).

\begin{theorem}\label{thm:first-four}
In \(d=4\) there is an exponent \(\gamma_1\) satisfying
\begin{equation}\label{eq:first-bracket}
 0.4185590085<\gamma_1<0.4185590086 .
\end{equation}
For \(0<\gamma<\gamma_1\), only window one maximizes. At \(\gamma_1\), precisely windows one and two maximize, and \((C_2-C_1)'(\gamma_1)>0\). For \(\gamma_1<\gamma\le21/50\), only window two maximizes. Each winning window on this range has a unique interior maximizing scale. For all \(\gamma_1<\gamma<1\) the one-level window is strictly suboptimal.
\end{theorem}

\begin{proof}
Here \(a=3/2,\ \mu_j=(j+1)(j+2)(2j+3)/6\), and \(P_{4,\gamma}=\Gamma(2-\gamma)\Gamma(1+\gamma)/4\).

\paragraph{The finite comparisons.}
At \(g=21/50\), every window \(N\ge28\) has \(s\le2/57\). Dropping the negative lower monomial in \eqref{eq:sum} gives \(3F_g(t)\le Q_s f_0\), where \(f_0(u)=u^{3-2g}(1-u^2)^g\) on \((0,1)\). This is unimodal. Each positive superlevel set is an interval of length \(l\) containing at most \(l/s+1\) grid points, hence \(Q_s f_0\le P_{4,g}+s\max f_0\). Writing \(r=3-2g\), we obtain
\begin{equation}\label{eq:first-tail}
 \sup_{N\ge28}\frac{C_N(g)}{C_1(g)}
 \le\frac{P_{4,g}+(2/57)(r/3)^{r/2}(2g/3)^g}{3m_g}
 <\frac{9999}{10000}.
\end{equation}
Let \(g_l,g_u\) denote the decimal endpoints in \eqref{eq:first-bracket}. The further inequalities needed are
\begin{align}
 \max_{3\le N\le27} C_N(g)/C_1(g)&<987/1000,\label{eq:first-finite}\\
 C_2(g_l)/C_1(g_l)&<0.999999999974,\qquad
 F_{g_u}(13621944724/10^{11})/m_{g_u}>1.0000000000260 .\label{eq:first-witness}
\end{align}
The last argument lies in the interior of window two.

Here is the certificate for \eqref{eq:first-tail}--\eqref{eq:first-witness}. The ancillary file \texttt{certify-first-transition.py} uses python-flint 0.9.0 with 150-bit Arb ball arithmetic. All input exponents, energy levels, midpoints, and comparison bounds are rational. Strict ball comparisons require disjoint enclosures. For a finite window and a fixed exponent \(g\), the function \(F_g=t^{2-g}S(t)\), \(S(t)=\sum_{j<N}\mu_j(e_j-t)^g\), is strictly log-concave on its interior: \(S>0\) is concave and \((2-g)\log t\) has negative second derivative. Starting with \([e_N,e_{N-1}]\), bisect 55 times using the sign of
\[
 \sum_{j<N}\mu_j(e_j-t)^{g-1}\big((2-g)e_j-2t\big),
\]
which equals the sign of \(F_g'\). A positive sign retains the upper half and a negative sign the lower half, including a possible endpoint maximum. The script requires a strict comparison at each midpoint. The resulting interval \([l,h]\) contains the unique maximum, whose ratio to \(m_g\) is at most
\[
 h^{2-g}\sum_{j<N}\mu_j(e_j-l)^g/m_g .
\]
This bound verifies \eqref{eq:first-finite} and the upper bound at \(g_l\). Direct ball evaluation gives \eqref{eq:first-tail} and the lower witness at \(g_u\). A second script, \texttt{verify-first-transition.py}, verifies the comparisons at 192 bits. In \(y=t/e_0\), the log ratio \(J(y)=\log(F_g(e_0y)/m_g)\) has \(J''\le-c\) with \(c=(2-g)/r_{N-1}^2\). Thus for any interior trial \(w\), \(\max J\le J(w)+J'(w)^2/(2c)\). This provides a whole-window upper bound independent of the bisection.

\paragraph{From the enclosure to the transition.}
Equations \eqref{eq:first-tail} and \eqref{eq:first-finite} give a strict gap below one throughout the union of closed windows \(N\ge3\) for every \(0<\gamma\le21/50\), by \eqref{eq:first-monotone}. At \(g_l\) the upper bound in \eqref{eq:first-witness} adds window two to this exclusion, and that enlarged exclusion propagates to all smaller exponents.

The function \(H(\gamma)=C_2(\gamma)/C_1(\gamma)\) is continuous near \([g_l,21/50]\), since the physical interval \([e_2,e_1]\) is compact and fixed. Equation \eqref{eq:first-witness} supplies an equality \(H(\gamma_1)=1\) in \((g_l,g_u)\). Whenever \(H(\gamma)\ge1\) in the indicated range, its maximizing \(t\) is interior. At \(e_2\) the value belongs also to the closure of the excluded third window, and at \(e_1\) it lies strictly below the unique one-level maximum. Strict log-concavity gives a unique optimizer. Keep its \(x\) fixed and increase \(\gamma\) to \(\gamma'\le21/50\). At least two levels remain occupied, \(Q_{\gamma'}(x)>H(\gamma)\), and the exclusion of all higher windows forces the new scale to stay in window two. Thus \(H(\gamma')>H(\gamma)\). This proves uniqueness of the tie and identifies all winners through \(21/50\). Keeping the tie's \(x\) fixed even for \(21/50<\gamma<1\) still gives \(Q_\gamma(x)>1\) by \eqref{eq:first-monotone}, excluding any return of window one.

At the interior tie the second derivative of \(\log F_\gamma\) is strictly negative. The optimizing \(x\) is smooth near the tie by the implicit function theorem. Stationarity then gives \(H'(\gamma_1)=\partial_\gamma Q_\gamma(x)|_{\gamma=\gamma_1}>0\). Hence \((C_2-C_1)'(\gamma_1)=C_1(\gamma_1)H'(\gamma_1)>0\).
\end{proof}

\subsection{The first transition in dimension five}

\begin{theorem}\label{thm:first-five}
In \(d=5\) the first transition satisfies
\begin{equation}\label{eq:first-five-bracket}
 0.144975984197<\gamma_1<0.144975984198 .
\end{equation}
Window one wins uniquely below \(\gamma_1\). Exactly windows one and two tie at \(\gamma_1\), with \((C_2-C_1)'(\gamma_1)>0\). Window two wins uniquely for \(\gamma_1<\gamma\le3/20\). Each winning window on these ranges has a unique interior maximizing scale, and \(C_1(\gamma)<L_5(\gamma)\) for every \(\gamma_1<\gamma<1\).
\end{theorem}

\begin{proof}
Here \(b=5/2\), \(k=j+2\), and the multiplicity is \(w_k=k^2(k^2-1)/12\). We first exclude every window with three or more levels using rational comparisons at \(g=3/20\). Write \(K=N+1\) for the largest occupied \(k\) in the window interior, \(u=K^2t\le1\), and \(h=32m_g=(47/50)^{47/20}(3/50)^{3/20}\). Summing the multiplicities and their first energy moments gives
\[
 M_K=\sum_{k=2}^K w_k=\frac{K(K-1)(K+1)(K+2)(2K+1)}{120},\qquad
 E_K=\sum_{k=2}^K w_k/k^2=\frac{K(K-1)(2K+5)}{72}.
\]
Apply Jensen's inequality for the concave power \(v^g\) to the levels before \(K\). With \(B_K=K^2 E_{K-1}/M_{K-1}=5K(2K+3)/(3(K+1)(2K-1))\), this gives
\begin{equation}\label{eq:five-jensen}
 F_g(t)\le K^{-5}u^{b-g}\big[M_{K-1}(B_K-u)^g+w_K(1-u)^g\big].
\end{equation}
For \(K\ge6\), \(B_K\le2\) since \(2K^2-9K-6\ge0\). The function \(u^{b-g}(2-u)^g\) increases through \(u=1\), and \(u^{b-g}(1-u)^g\) has maximum \(h\). Put \(z=1/K\), \(A=1/(60m_g)\), and \(D=8/3-5A/2\). Raising to power 20 gives \(A<17/18\), so \(D>0\). Substituting the weights into \eqref{eq:five-jensen} gives
\[
 F_g(t)/m_g\le (1-z^2)\big[A(1-2z)(1-z/2)+8z/3\big]
 = A+Dz-Dz^3-Az^4\le 7A/12+4/9<215/216 .
\]
For \(K=4,5\), split at \(c=39/40\). The first weighted term in \eqref{eq:five-jensen} increases through \(u=1\) because \(47B_K/50>1\), and the second peaks at \(47/50<c\). Upper bounds for the two terms after division by \(m_g\), in units of \(1/1000\), are
\[
 \begin{array}{c|cc|cc}
 &\multicolumn{2}{c|}{0\le u\le c}&\multicolumn{2}{c}{c\le u\le1}\\
 K&\text{first}&\text{last}&\text{first}&\text{last}\\ \hline
 4&370&625&392&598\\
 5&462&512&489&490
 \end{array}
\]
These entries are rational comparisons after taking twentieth powers. For a term with weight \(w\), scaled energy \(v\) and argument \(u\), the normalized twentieth power is
\[
 (32w/K^5)^{20}(50u/47)^{47}\big(50(v-u)/3\big)^3 .
\]
In the first pair of columns use \(u=c,47/50\), respectively, and in the last pair \(u=1,c\). Thus all \(N\ge3\) satisfy \(C_N(g)/C_1(g)<249/250\). In window two, \(K=3,\ u=19/20\) gives scaled energies \(9/4,1\), weights \(1,6\), and normalized contributions exceeding \(214/1000,788/1000\), respectively. In particular \(C_2(g)>C_1(g)\).

For small positive \(\gamma\), window two satisfies \(F_\gamma(t)\le7 e_1^{b-\gamma} e_0^\gamma\), so \(\limsup_{\gamma\downarrow0}C_2/C_1\le7(e_1/e_0)^{5/2}=224/243<1\). The higher-window exclusion propagates to all \(0<\gamma\le3/20\) by \eqref{eq:first-monotone}. The crossing argument in the proof of Theorem~\ref{thm:first-four} now applies: an equality or excess in the second window is interior, its log objective has strictly negative second derivative, and holding the optimizing \(x\) fixed strictly increases its value as \(\gamma\) grows. These facts give the unique crossing, transversality, and permanent exclusion of window one above it.

For the decimal enclosure, take the interior trial \(t_0=10592622751/10^{11}\). In window two \(L(t)=\log(F_\gamma(t)/m_\gamma)\) satisfies \(L''\le-D_\gamma\), \(D_\gamma=(b-\gamma)/e_1^2\). Hence
\[
 \exp L(t_0)\le C_2/C_1\le
 \exp\big(L(t_0)+L'(t_0)^2/(2D_\gamma)\big).
\]
The script \texttt{certify-five.py} checks the preceding rational inequalities exactly. At the left endpoint of \eqref{eq:first-five-bracket} the 150-bit Arb upper bound is below \(0.999999999999957\), and at the right endpoint the lower witness exceeds \(1.000000000000433\).
\end{proof}

\subsection{Exclusion of the first window in dimensions six and higher}

\begin{proposition}\label{prop:no-one-six}
For each integer \(d\ge6\), \(C_1(\gamma)<L_d(\gamma)\) throughout \(0<\gamma<1\).
\end{proposition}
\begin{proof}
Carvalho Corso, Weidl and Zeng determine the optimal Coulomb counting windows at exponent zero \cite[Theorem~1.4]{CCWZ}. Here it suffices to compare the first two. For fixed \(r_2<x<r_1\), precisely two terms of \eqref{eq:first-monotone} survive as \(\gamma\downarrow0\), with total multiplicity \(d+2\). The limiting value \((d+2)x^b\) exceeds one for \(x\) sufficiently close to \(r_1\). Indeed \((d+2)r_1^b=(d+2)((d-1)/(d+1))^d\) exceeds one at \(d=6\), where it is \(8(5/7)^6\), and increases thereafter. The power factor has logarithm \(-2\sum_{k\ge0}d^{-2k}/(2k+1)\), increasing in \(d\). Keeping such an \(x\) fixed in \eqref{eq:first-monotone} proves the strict inequality at every positive exponent below one.
\end{proof}

\subsection{The maximizing counts through exponent \texorpdfstring{\(3/4\)}{3/4} in dimension four}

\begin{theorem}\label{thm:finite-four}
In dimension four there are exactly 461 transition exponents in \(0<\gamma\le3/4\), in strictly increasing order \(\gamma_1,\dots,\gamma_{461}\). At \(\gamma_N\) precisely windows \(N\) and \(N+1\) maximize, and \((C_{N+1}-C_N)'(\gamma_N)>0\). Window one is the unique winner below \(\gamma_1\), window \(N+1\) is the unique winner on \((\gamma_N,\gamma_{N+1})\) for \(1\le N<461\), and window 462 is the unique winner on \((\gamma_{461},3/4]\). Each winning window has a unique interior maximizing scale.
\end{theorem}

\begin{proof}
Theorem~\ref{thm:first-four} covers \(0<\gamma\le0.41855\), where only window one wins. For the closed interval \([0.41855,3/4]\), Proposition~\ref{prop:explicit-four} bounds the contribution of all windows above a chosen cutoff. The remaining window optima can be compared throughout intervals in \(\gamma\), since the logarithm of each unnormalized optimum is convex in \(\gamma\). Appendix~\ref{app:finite-four} gives the comparison, the uniqueness and transversality tests, and the certificate covering the full interval. The first crossing agrees with Theorem~\ref{thm:first-four} on their common range.
\end{proof}

For example, the unique maximizing counts at \(\gamma=0.60,0.70,0.74\) are \(9,77,302\). The second and last crossings in the certified interval satisfy
\begin{align}
 0.487820324498&<\gamma_2<0.487820324582,\notag\\
 0.749985467312&<\gamma_{461}<0.749985467372.\label{eq:finite-four-examples}
\end{align}
The certificate gives disjoint rational brackets of width at most \(10^{-10}\) for all 461 exponents.

\subsection{The maximizing counts through exponent \texorpdfstring{\(3/4\)}{3/4} in dimension five}

\begin{theorem}\label{thm:finite-five}
In dimension five there are exactly 541 transition exponents in \(0<\gamma\le3/4\), in strictly increasing order \(\gamma_1,\dots,\gamma_{541}\). At \(\gamma_N\) precisely windows \(N,N+1\) maximize, and \((C_{N+1}-C_N)'(\gamma_N)>0\). Window one is the unique winner on \((0,\gamma_1)\), window \(N+1\) on \((\gamma_N,\gamma_{N+1})\) for \(1\le N<541\), and window 542 on \((\gamma_{541},3/4]\). Each winning window has a unique maximizing scale in its interior.
\end{theorem}

\begin{proof}
Theorem~\ref{thm:first-five} gives the unique one-level optimum up to \(\gamma=0.14497\). From there to \(3/4\), Appendix~\ref{app:finite-five} compares the finite window optima and bounds the infinite tail by Proposition~\ref{prop:explicit-five}. The two computations overlap at the first crossing in \eqref{eq:first-five-bracket}.
\end{proof}

For example, window 27 wins at \(\gamma=0.60\), window 144 at \(0.70\), and window 399 at \(0.74\). The second and the last crossing in the certified interval satisfy
\begin{align}
 0.291004207774&<\gamma_2<0.291004207845,\notag\\
 0.749944699285&<\gamma_{541}<0.749944699344.\label{eq:finite-five-examples}
\end{align}

\appendix
\section{Effective quadrature and window comparison in dimension four}\label{app:finite-four}

Write \(g=\gamma\), \(p=1+g\), \(b=3-2g\), \(P=P_{4,g}=\Gamma(2-g)\Gamma(1+g)/4\), and \(D=\pi g/(8\sin\pi g)\). Put \(r=1/s\). Formula~\eqref{eq:sum} gives the numerator of the ratio in the form
\[
 T(s)=P R_{4,g}(s)=r^{-4}\sum_{\substack{k=j+3/2<r\\ j\ge0}}
               k(k^2-1/4)(r^2/k^2-1)^g.
\]
An explicit remainder will let us compare a finite maximizer with every untested window. Write \(M(u)=\Gamma(u)/(2\pi)^u\), \(Z(u)=M(u)\zeta(u)\), and \(A(\theta)=2^g\zeta(-g,\theta)\), extended continuously and periodically to the real line.

\begin{proposition}\label{prop:explicit-four}
Let \(0<g<1,\ 0<s\le1\), and \(\theta=\{1/s-1/2\}\). Then
\begin{equation}\label{eq:explicit-four}
 T(s)=P-Ds^2+s^p A(\theta)+h s^{b+1}+R,\qquad
 |R|\le Ls^{b+3}+U(s,g)s^{p+1},
\end{equation}
where \(h=\zeta(-b,1/2)-\tfrac14\zeta(2-b,1/2)\) and
\begin{align*}
 L &=2\big[M(b+3)+M(b+1)/4\big],\\
 U(s,g)&=2^{1+g}\left[
 (b+g/2)\sum_{j=0}^{3}\binom{3}{j}s^j Z(p+1+j)
 +\frac{s}{4}\sum_{j=0}^{2}\binom{2}{j}s^j Z(p+j)\right].
\end{align*}
The bound is uniform in the edge phase, including \(\theta=0\). For each \(g_0>0\), \(L\) and \(U(s,g)\) are bounded for \(g_0\le g<1,\ 0<s\le1\).
\end{proposition}

\begin{proof}
Set \(f(z)=(z^b-s^2 z^{b-2}/4)(1-z^2)^g\) on \(0<z<1\), extended by zero elsewhere on the real axis. Its integral is \(P-Ds^2\) by the beta integral. The half-shift sum \(s\sum_{k\in\mathbb Z+1/2}f(sk)\) equals \(T(s)\), since the node \(k=1/2\) has zero weight.

For frequency \(m\ge1\) deform \(\int_0^1f(z)e^{2\pi i m z/s}\dd z\) into the upper half-strip, choosing powers positive on \((0,1)\). Its value is
\[
 i\int_0^\infty \big[f(iy)-e^{2\pi i m/s}f(1+iy)\big]e^{-2\pi m y/s}\dd y.
\]
The top edge tends to zero exponentially. The endpoint powers \(b-2>-1\) and \(g>0\) allow the corner arcs to shrink. Multiply by \((-1)^m\), add the conjugate terms, and sum with an Abel factor \(\rho^m\), \(0<\rho<1\). The periodized integrable function is continuous at the half shift, including when a node hits the upper endpoint, so its Abel means there converge to the lattice sum. With \(v=2\pi y/s\), the geometric factors on the left and right have absolute values at most \(e^{-v}\) and \((e^v-1)^{-1}\), respectively. At zero the corresponding bounds involve \(y^{b-2}\) and \(y^{g-1}\), both integrable. Exponential decay at infinity justifies taking \(\rho\uparrow1\) inside the integrals.

The lower-end correction to the integral is
\[
 2\sin(\pi b/2)\int_0^\infty
 \frac{(y^b+s^2y^{b-2}/4)(1+y^2)^g}{e^{2\pi y/s}+1}\dd y .
\]
Replacing \((1+y^2)^g\) by one gives \(hs^{b+1}\). Indeed the moment of \(y^{u-1}\) against this kernel is \(s^uM(u)\eta(u)\), \(u>0\), with \(\eta\) the Dirichlet eta function. This follows by expansion for \(u>1\) and continuation to \(\Re u>0\). For \(c>-1\) the functional equation and \(\zeta(z,1/2)=(2^z-1)\zeta(z)\) give
\(\zeta(-c,1/2)=2\sin(\pi c/2)M(c+1)\eta(c+1)\) by continuity at removable values. The term at shift \(1/2\) cancels between the two monomials, so \(h=h_{1-g}\) in \eqref{eq:poles}. As \(0\le(1+y^2)^g-1\le y^2\), the error is bounded by \(Ls^{b+3}\).

For the upper end put \(H_c(y)=(1+iy)^c(1+iy/2)^g\) and \(K(v,\theta)=(e^{v-2\pi i\theta}-1)^{-1}\). Its correction is
\[
 2\Re\int_0^\infty -i(-2iy)^g
       \big[H_b(y)-s^2 H_{b-2}(y)/4\big]K(2\pi y/s,\theta)\dd y .
\]
Replacing the square bracket by one gives \(s^p A(\theta)\). To see this, expand \(K=\sum_{m\ge1} e^{-mv+2\pi i m\theta}\), integrate \(y^g\) termwise, and apply the absolutely convergent Hurwitz Fourier series \cite{DLMF}. The same integrable majorant works at every phase. By the product rule, \(|H_b'(y)|\le (b+g/2)(1+y)^3\), since \(1<b<3\) and \(0<g<1\). Hence \(|H_b(y)-1|\le (b+g/2)y(1+y)^3\), while \(|H_{b-2}(y)|\le(1+y)^2\). The moment of \(y^{u-1}\) against \((e^{2\pi y/s}-1)^{-1}\) equals \(s^uZ(u)\) for \(u>1\). Integrating the two polynomial bounds yields \(U(s,g)s^{p+1}\). Its coefficients remain bounded as \(g\uparrow1\), since \(p\to2\).
\end{proof}

\paragraph{A bound for all windows above a cutoff.}
The closure of window \(N\) is \(N+1/2\le r\le N+3/2\). For \(N\ge K\), it follows that \(s\le S=(K+1/2)^{-1}\). At a trial phase \(0<t<1\), put \(B=A(t)+|A'(t)|\). A tangent bounds \(A\) above on \([0,1]\), since \(A''(t)=-2^g g(1-g)\zeta(2-g,t)<0\). Thus \(\max A\le B\). The test \(pB>2D S^{2-p}\) makes \(Bs^p-Ds^2\) increasing up to \(S\). All terms of the error majorant in \eqref{eq:explicit-four} are increasing there. At each exponent where the test succeeds we obtain
\begin{equation}\label{eq:finite-four-tail}
 P\sup_{N\ge K}C_N\le P+B S^p-D S^2+\max(h,0)S^{b+1}
       +L S^{b+3}+U(S,g)S^{p+1}.
\end{equation}

\paragraph{Comparing windows throughout an exponent interval.}
We adapt the three-dimensional comparison in \cite[Theorem~1.5]{PeiFull}. On a closed window use \(x=r^{-2}\). The objective is \(x^{2-g}\sum_k k(k^2-1/4)(k^{-2}-x)^g\). The positive sum is concave in the interior and \((2-g)\log x\) is strictly concave, so the log objective is strictly concave. Continuity of the objective on the closure and positivity in the interior give a unique maximum, with a possible zero endpoint excluded. At a boundary in \(r\), an increment \(\delta>0\) admits a new term of order \(\delta^g\) with positive coefficient, whereas the old terms change by \(O(\delta)\). Thus a global maximizing scale lies in the interior of its window.

Let \(F_N(g)=\log(P C_N(g))\). At a trial interior radius set \(a_k=r^2/k^2-1\) and take averages with weights \(k(k^2-1/4)a_k^g\). Then
\[
 H=\partial_{\log r}\log T=\langle 2g/a_k-(4-2g)\rangle,\qquad
 E=\partial_g\log T=\langle\log a_k\rangle .
\]
The trial value of \(\log T\) bounds \(F_N\) below. Its tangent in \(x\) bounds \(F_N\) above by that value plus \((r^2/2)|H|\) times the window width in \(x\). When opposite signs of \(H\) bracket an interior optimum, the shorter interval containing both the optimum and the trial suffices.

At fixed scale, the second \(g\)-derivative of \(\log T\) is the weighted variance of \(\log a_k\). Thus \(F_N\) and \(\sup_{N\ge K}F_N\) are convex. On a closed exponent interval \([l,u]\), a chord between two upper bounds for a competitor lies above it. The exponent tangent at a fixed trial scale for another window is a lower bound for that window throughout \([l,u]\). If this tangent exceeds the chord at both endpoints, the competitor is eliminated on the whole interval. This applies also to the infinite tail, with \eqref{eq:finite-four-tail} at \(l,u\). Strict eliminations persist under bisection, even if the eliminating window is itself later eliminated.

When two adjacent windows \(i,i+1\) remain, the unique maximizing scale in each closed window gives \(F_N'=E\) at the optimum. Indeed on a neighborhood of any \(g>0\), the objective and its \(g\)-derivative are continuous on the compact window, with \(a_k^g\log a_k\) taken as zero at \(a_k=0\). Squeezing the difference quotients of the positive maximum between those at the old and new maximizers gives the formula. Convexity then yields
\[
 (F_{i+1}-F_i)'(g)\ge F'_{i+1}(l)-F'_i(u),\qquad l\le g\le u.
\]
The right-hand side is bounded below using enclosures for the optimizers at the two endpoints. A positive lower bound and opposite endpoint signs yield exactly one crossing. With equal strict endpoint signs the same test excludes a crossing. At a tie \(C_{i+1}=C_i>0\), so the strict derivative of the log ratio also gives \((C_{i+1}-C_i)'>0\).

\paragraph{Certificate and independent checks.}
Program \texttt{certify.py} evaluates these comparisons with 128-bit Arb ball arithmetic. Its input and subdivision points are rational, in units of \(10^{-12}\). Floating-point iteration proposes trial radii. Strict interval inequalities certify the objective bounds, stationarity brackets, tail monotonicity and all eliminations. Each initial interval starts with all \(1\le N<K\) and the tail \(N\ge K\). The program bisects until the strict comparisons leave a single winner or two adjacent candidates passing the derivative test. It records each crossing in order and bisects to enclose its location.

Across 19 consecutive intervals from \(0.41855\) to \(3/4\), the computation accepts 9,742 closed cells. Shared endpoints have the same unique winner. It finds 461 distinct transitions, from window one at the left endpoint through window 462 at the right endpoint. On the last interval the cutoff is \(K=585\), so 584 windows are compared individually before elimination. The text files give every crossing bracket and a positive lower bound for its local logarithmic derivative gap. The accompanying \texttt{replay.py} checks coverage, bracket order and agreement with a fresh calculation of any specified block.

A separate 160-bit check uses the original energies and multiplicities from Section~\ref{sec:first-transition}. With \(y=x/e_{N-1}\le1\), the log objective \(J\) has \(J''\le-(2-g)\) throughout the window. At each interior trial \(w\), strong concavity gives
\[
 J(w)\le\max J\le J(w)+\frac{J'(w)^2}{2(2-g)}.
\]
Applied on both windows at both ends of every bracket, these enclosures confirm all 922 strict endpoint signs. A further implementation in the original energy coordinate uses 176-bit arithmetic to enclose the maximizing scale by strong concavity. It confirms the signs and positive derivative gaps at all 461 brackets. At both endpoints of each of the 19 intervals, it compares every finite competitor and the analytic tail with the winning window, using bisection for the maximum of \(A\). The independent verifier also certifies every full interval by convexity in the exponent, using the recorded winners only to propose comparisons. At \(g=3/4\) the log gap from window 462 to every competitor exceeds \(6.0\times10^{-12}\). The implementations use the same Arb library and quadrature inequality. The files and replay commands are listed in the source archive.

\section{The complete four-dimensional staircase}\label{app:complete-four}

\begin{theorem}\label{thm:complete-four}
In dimension four and on the exponent range \(0<\gamma<1\), there are strictly increasing exponents
\(\gamma_N\uparrow1,\ N=1,2,\ldots\), with the following properties.
Window one uniquely maximizes for \(0<\gamma<\gamma_1\).
At \(\gamma_N\) precisely windows \(N,N+1\) maximize, and
\((C_{N+1}-C_N)'(\gamma_N)>0\).
On \((\gamma_N,\gamma_{N+1})\) the unique winner is \(N+1\).
Each winning window has a unique interior maximizing scale.
\end{theorem}

Theorem~\ref{thm:finite-four} gives the first 461 transitions, including
\(0.749985467312<\gamma_{461}<0.749985467372\), and identifies 462 as
the unique winner at \(3/4\).
We prove that for \(3/4\le g=\gamma<1\) the winning index is determined
by a strictly increasing real threshold coordinate. The lower-order
Riesz means first exclude the short windows throughout this half-open
interval. For the remaining windows, the two edge integrals in the
proof of Proposition~\ref{prop:explicit-four} give derivative bounds
strong enough to compare consecutive integers.

\subsection*{Excluding scales below the semiclassical value}

Write \(\ee=1-g,\ p=2-\ee,\ b=1+2\ee,\ q=2+2\ee\).
In the variable \(t=s^2\) let \(T_g= P_{4,g}R_{4,g}\).
For \(\delta>0,\ g+\delta<2\), the level formula and beta integration give
\[
 T_{g+\delta}(t)=
 \frac{\Gamma(1+g+\delta)t^{2-g-\delta}}{\Gamma(1+g)\Gamma(\delta)}
 \int_t^\infty (u-t)^{\delta-1}u^{g-2}T_g(u)\dd u .
\]
The same integral takes the constant \(P_{4,g}\) to \(P_{4,g+\delta}\).
Consequently a uniform strict upper bound \(c<1\) for \(T_g/P_{4,g}\)
on \(t\ge t_0\) propagates as an upper bound \(c\) to higher orders.
At \(g=3/4\) the energy-coordinate enclosures of
Appendix~\ref{app:finite-four} give \(C_N<0.999997\) for each
\(N\le200\). Thus this entire region stays below the semiclassical value.

Put \(D_s=s\partial_s,\ v=s^\ee,\ w=v/\ee,\ G=\ee D,\ H=\ee h\),
using \(D,h,A\) from Proposition~\ref{prop:explicit-four}. Its contour
integrals define the excess \(E=T-P_{4,g}\) for independent \(s,\theta\):
\[
 E=s^p(A-Dv+hv^3)+R,\qquad e_j=s^{-p}D_s^j R\quad(0\le j\le2).
\]
Write \(S=1/200\) and \(B=\max A\). Table~\ref{tab:effective-four-errors}
and the coefficient bounds below imply negative excess whenever
\(s\le S,\ w\ge1.1\). In fact \(B-Dv+hv^3+0.11S\) is convex in \(v\)
and strictly negative at \(v=1.1\ee\) and \(v=S^\ee\).

For a real label \(n\) take \(r=n+1/2+\theta,\ s=1/r\), and set
\(M(n,g)=\max_{0\le\theta\le1} E(s,\theta,g)\). At integer labels,
\(M(N,g)=P_{4,g}(C_N(g)-1)\). Define
\[
 n_0=\max\{200,(1.1\ee)^{-1/\ee}-3/2\}.
\]
The two preceding exclusions give \(M(N,g)<0\) at every integer
\(N<n_0\), and \(M(n_0,g)<0\) also at the real endpoint. Indeed when
\(n_0>200\) all phases at \(n_0\) have \(w\ge1.1\).
For \(n\ge n_0\) all phases satisfy \(s<S,\ w<1.11\), using
\(((n+3/2)/(n+1/2))^\ee\le(201.5/200.5)^{1/4}\).
For fixed \(\ee>0\), testing phase \(0.45\), where \(A>0.079\), gives
\(M(n,g)>0\) for all large \(n\), while \(M(n,g)\to0\).

\subsection*{Phase and radial derivatives}

At fixed independent \(s,\theta\) define
\begin{align*}
 J &= s^{-p}D_s E=pA-2Dv+qh v^3+e_1,\\
 L &= D_sJ=\ee[-2Dv+3qh v^3]+e_2-pe_1,\qquad K=(p+1)J+L .
\end{align*}
The uniform estimates below give \(2Dv<0.28,\ 0<hv^3<0.00384\) and
\(|A|<0.23\) on this range. Therefore \(|J|<0.76,\ |L|<0.085,\ |K|<2.37\).

For a maximizing phase \(\theta\), compare its value to phase \(0.45\)
at the same \(n\). To put the two values at a common radius, integrate
\(D_s E\) in \(\log s\) over a distance at most \(S\).
In units of \(s_{0.45}^p\), the change is at most
\((201.5/200.5)^2\,0.76S\). The two errors at common radius cost at most
\(2(0.11)S\), hence \(A(\theta)>A(0.45)-0.005>0.074\).
Concavity of \(A\) and
\(A(0.45)-\max\{A(1/4),A(3/4)\}>0.023\) force the maximizing phase
into \(I=(1/4,3/4)\).

Subscripts on \(A,J,e_j\) now denote partial derivatives with \(s\) fixed.
The second phase derivative of the objective at fixed \(n\), divided by
\(s^p\), is
\[
 Q=A_{\theta\theta}+e_{0,\theta\theta}-2sJ_\theta+s^2K,\qquad
 J_\theta=pA_\theta+e_{1,\theta}.
\]
The integral test gives
\(\ee\zeta(1+\ee,\theta)\ge\theta^{-\ee}\), so \(A_{\theta\theta}
\le-2^gg<-1.26\). The endpoint bounds on \(A_\theta\) and concavity give
\(|A_\theta|<2\) on \(I\). Table~\ref{tab:effective-four-errors} implies
\(Q<-1\) there. Thus the maximizing phase is unique and smooth. Its
stationarity condition is \(A_\theta+e_{0,\theta}=sJ\), giving
\(|A_\theta|<1.31S<0.007\). Since
\(A_\theta(0.35)>0.03\) and \(A_\theta(0.56)<-0.03\), the phase lies
in \((0.35,0.56)\).

At the maximizing phase put \(V=sK-J_\theta\). Differentiation gives
\[
 M_n=-s^{p+1}J,\qquad
 M_{nn}=s^{p+2}(K-V^2/Q),\qquad \theta_n=-sV/Q.
\]
Indeed the mixed derivative of the objective in \(n,\theta\) is
\(s^{p+1}V\), and its second derivative in \(n\) at fixed phase is
\(s^{p+2}K\).

Consider \(|J|\le0.01\ee\). In this range
\[
 0.125<2Dv<0.193,\qquad 0.49<w<0.94,\qquad s/\ee<0.013 .
\]
For the first inequalities use \(pA>1.75(0.074)\), \(pA\le pB<0.179\),
\(qh v^3<2.5(0.00384)\), and \(|e_1|<0.28S\) in \(J\).
Divide by \(2G\) for the next two. For the last estimate,
\((0.94\ee)^{1/\ee}/\ee\) increases to its value at \(1/4\).
Since \(|e_2-pe_1|<1.36s\),
\[
 -0.22<L/\ee<-0.078,\qquad |K|<0.25\ee,\qquad K<-0.048\ee .
\]
Stationarity gives
\(\lvert J_\theta\rvert\le p s|J|+p|e_{0,\theta}|+|e_{1,\theta}|
<2.61s\), so \(|V|<2.68s\). As \(s^2\le0.005(0.013)\ee\) and \(Q<-1\),
we obtain \(M_{nn}<0\). Along the optimizing phase,
\[
 |dJ/dn|\le s|L|+(|J_\theta|+s|L|)s|V/Q|<0.002\ee .
\]

Write \(\ell=\log(1/s)\). Differentiating \(M_n\) in \(g\) gives
\[
 s^{-p-1}M_{ng}=\ell J-J_g-(V/Q)(A_{\theta g}+e_{0,\theta g}-sJ_g).
\]
The second factor in parentheses follows by differentiating the full
phase derivative at its zero. At fixed \(s,\theta\),
\[
 \ell J-J_g=\ell[J+2Dv-3qh v^3]-A-pA_g
          +2D_gv+2hv^3-qh_gv^3-e_{1,g}.
\]
Here the coefficient of \(\ell\) exceeds \(0.093\) and
\(\ell\ge\log200\). The bounds below give
\(2D_gv>2(0.11)(0.49)/\ee,\ A+pA_g<0.363,\)
\(q|h_g|v^3<2.5(0.16)\ee(0.94)^3<0.084\) and
\(|e_{1,g}|<12S\). Hence \(\ell J-J_g>0.4\).
The same identity yields \(s|J_g|<0.02\): the terms without \(\ell\)
in \(sJ_g\) are bounded in sum by
\(S(0.103+2(0.24)+0.008+0.084+12S)+2(0.14)(0.94)s/\ee\).
For the rest use \(s\ell\le S\log200\) and \(2Dv+3qh v^3<0.223\).
The contribution from phase optimization has magnitude below
\(2.68S(1.5+15S+0.02)<0.022\). This proves \(M_{ng}>0\).

\subsection*{Ordering the windows}

The real function \(M\) attains a positive maximum at an interior
\(m>n_0\). Every critical point has \(J=0\) and therefore \(M_{nn}<0\).
Two strict local maxima would have a minimum between them. Hence \(m\)
is unique, \(M\) is strictly increasing below \(m\) and strictly
decreasing above it. The bound \(w<0.94\) at \(m\) gives
\(m+3/2>(0.94\ee)^{-1/\ee}\), which exceeds 327 and exceeds
\((1.1\ee)^{-1/\ee}\) by a factor of at least \((1.1/0.94)^4\).
Consequently \(m-1>n_0\). Starting at \(J(m)=0\), the bound on
\(|dJ/dn|\) prevents \(|J|\) from reaching \(0.01\ee\) within one unit.
Thus \(M_{nn}<0<M_{ng}\) throughout \([m-1,m+1]\).

On \([m-1,m]\), put \(\Delta(x,g)=M(x+1,g)-M(x,g)\). Integration
gives \(\Delta_x<0<\Delta_g\), and \(\Delta(m-1,g)>0>\Delta(m,g)\).
Its unique zero \(\nu(g)\in(m-1,m)\) satisfies \(\nu'>0\).
By unimodality the unique winning integer is \(\lceil\nu\rceil\) when
\(\nu\) is noninteger, and precisely \(N,N+1\) win when \(\nu=N\).
The maximal integer value is positive since all sufficiently large
physical windows have positive excess. At an integer tie
\((C_{N+1}-C_N)'=\Delta_g/P_{4,g}>0\).
The bound on \(m+3/2\) gives \(\nu\to\infty\) as \(g\uparrow1\).
Theorem~\ref{thm:finite-four} at \(g=3/4\) forces \(461<\nu(3/4)<462\).
This proves Theorem~\ref{thm:complete-four}, including interior
uniqueness by the physical window argument in Appendix~\ref{app:finite-four}.

\subsection*{Uniform estimates used in the proof}

\begin{table}[ht]
\centering
\begin{tabular}{c|ccc}
all phases & \(\lvert e_0\rvert/s<0.11\) &
\(\lvert e_1\rvert/s<0.28\) & \(\lvert e_2\rvert/s<0.8\)\\
\(1/4\le\theta\le3/4\) &
\(\lvert e_{0,\theta}\rvert/s<0.55\) &
\(\lvert e_{1,\theta}\rvert/s<1.5\) &
\(\lvert e_{0,\theta\theta}\rvert/s<7\)\\
mixed with \(g\) &
\(\lvert e_{1,g}\rvert/s<12\) &
\(\lvert e_{0,\theta g}\rvert/s<15\) & \\
\end{tabular}
\caption{Derivative bounds for \(0<s\le1/200,\ 3/4\le g<1\). The last
row uses all phases for \(e_{1,g}\) and the interior interval for
\(e_{0,\theta g}\).}\label{tab:effective-four-errors}
\end{table}

The compact computations use python-flint 0.9.0 with 96-bit Arb
arithmetic. Program \texttt{coefficients.py} treats
\(0\le\ee\le1/4\) in 1,024 equal rational intervals. It verifies
\[
\begin{gathered}
 .103<G<.126,\quad 0<H<.126,\quad \ee^2 H<.0028,\quad
 .11<\ee^2 D_g<.14,\quad |\ee^2 h_g|<.16,\\
 B<.103,\quad pB<.179,\quad A(1)>-.23,\quad A(.45)>.079.
\end{gathered}
\]
The bound for \(B\) is \(A(t)+A'(t)^2/2\) at \(t=1/2-0.37\ee\),
since \(A''\le-1\). Concavity and equal endpoint values give
\(A\ge A(1)\). The same program verifies the stated phase value and
slope bounds and, on \([.35,.56]\) in subintervals of width .001,
\(-.24<A_g<.13,\ |A_{\theta g}|<1.5\).

For endpoint evaluation put \(\sigma=\sin(\pi\ee)/(\pi\ee)\) and
\(\zeta_0(z,t)=\zeta(z,t)-1/(z-1)\). Then \(G=(1-\ee)/(8\sigma)\) and
\(\ee^2D_g=\ee/(8\sigma)+(1-\ee)\cos(\pi\ee)/(8\sigma^2)\).
In \(h=1/(8\ee)+h_0\) the regular part is
\(h_0=\zeta(-1-2\ee,1/2)-\zeta_0(1-2\ee,1/2)/4\).
For the cubic at \(1.1\ee\) the check is
\(B-1.1G+(1.1)^3\ee^2H+0.11S<0\).
At \(v=S^\ee\) it is
\[
 B-(D-h)v-Hv(1-S^{2\ee})/\ee+0.11S<0 .
\]
The quotient decreases in \(\ee\), and
\(D-h\ge[-1+\ee\pi^2(1/6-\pi^2\ee^2/120)]/(8\sigma)-h_0\) by the
alternating sine expansion. These formulas retain the cancellation at
\(\ee=0\).

The Hurwitz enclosures and first derivatives use the Euler--Maclaurin
formula after two summands. With \(X=2+t,\ W=(z)_4\), the terms for the
tail are
\[
 \frac{X^{1-z}}{z-1}+\frac{X^{-z}}2+
 \frac{zX^{-z-1}}{12}-\frac{(z)_3 X^{-z-3}}{720}.
\]
For \(U=X^{-z-3}/[720(z+3)]\), the remainder is bounded by
\(|W|U\), and its \(z\)-derivative by
\([|W'|+|W|(\log X+1/(z+3))]U\). Indeed
\(\sup|B_4|=1/30,\ X>1,\ z>-3\) in the Bernoulli remainder.
For the deflated integral term use
\(-\log X\int_0^1e^{cu}\dd u,\ c=(1-z)\log X\).
Its derivative is \((\log X)^2\int_0^1u e^{cu}\dd u\). Seven Taylor
terms have remainder at most \(|c|^7e^{|c|}/7!\) in either integral.

For Table~\ref{tab:effective-four-errors}, \texttt{errors.py} divides the
exponent range into 256 rational intervals. Rescale \(y=su\) in the
two edge integrals of Proposition~\ref{prop:explicit-four}.
For the lower error \((1+x)^g-1,\ x=s^2u^2\), its first three
\(D_s\)-derivatives of orders \(0,1,2\) are bounded in magnitude by
\(x,2x,4x\), respectively. Before normalizing by \(s^p\), the prefactor
is \(s^{b+1}\); the remaining weights are \(u^b+u^{b-2}/4\) and the
Fermi kernel. Thus
\[
 |s^{-p}D_s^jR_{\rm lower}|
 \le 2(b+3)^j s^{b+3-p}[M(b+3)+M(b+1)/4]\quad (j=0,1,2).
\]
Here \(M(u)=\Gamma(u)/(2\pi)^u\) as in Proposition~\ref{prop:explicit-four}.
The lower integral is phase independent.

For the upper integral write \(Y=y\partial_y,\)
\(c_1(\alpha)=|\alpha|+g/2,\)
\(c_2(\alpha)=|\alpha(\alpha-1)|+|\alpha|g+g(1-g)/4\).
For \(\alpha=b,b-2\), product differentiation gives
\(|H_\alpha^{(i)}(y)|\le c_i(\alpha)(1+y)^m,\ i=1,2\),
with \(m=3,2\), respectively. Hence the upper bounds for
\(|Y^i(H_b-1)|,\ i=0,1,2\), are
\(c_1(b)y(1+y)^3,\ c_1(b)y(1+y)^3,\)
and \([c_1(b)y+c_2(b)y^2](1+y)^3\).
For \(Y^i H_{b-2}\), use \((1+y)^2\) at \(i=0\), and the analogous
derivative bounds with \(m=2\) at \(i=1,2\).
Include the exterior powers \(s^p,s^{p+2}\) by Leibniz's rule. For
\(K=(e^{2\pi u-2\pi i\theta}-1)^{-1}\) the phase derivatives of orders
\(0,1,2\) on \(I\) are bounded by \(e^{-2\pi u}\) times
\(1,2\pi,2(2\pi)^2\), respectively: the denominator
\(1-e^{-2\pi u+2\pi i\theta}\) has modulus at least one there.
At unrestricted phase, \(|K|\le(e^{2\pi u}-1)^{-1}\).
After dividing by \(s\) all upper bounds have nonnegative
coefficients in \(s\), so evaluation at \(S\) suffices. The remaining
moments of \(u^{z-1}\) are \(M(z)\) or \(M(z)\zeta(z)\).

For the mixed bounds differentiate at fixed \(s,\theta\) after the
rescaling. The logarithmic derivative of \((-2iu)^g\) is bounded by
\(3+u+u^{-1/2}\). For \(\alpha=b,b-2\),
\[
 \partial_g H_\alpha= H_\alpha Z,\qquad
 Z=-2\log(1+iy)+\log(1+iy/2),\qquad |Z|\le2.5y,\quad |Z'|\le2.5 .
\]
Apply the product rule also to
\((p+Y)(H_b-1)\) and \((p+2+Y)H_{b-2}\) in \(e_1\).
In the lower integral the factor
\((b+1+D_s)[(1+x)^g-1]\) is bounded by \((b+3)x\), and its
\(g\)-derivative by \(2x+(b+3)x(1+x)\). The other derivatives cost
\(\pi\) from the sine, \(2|\log u|\) from the powers of \(u\), and
\(3|\log s|\) from \(s^{b+1-p}\). Here
\(s^{1+3\ee}|\log s|\le S\log(1/S)\) after division by \(s\) and
extraction of \(x\). These integrable majorants justify the
differentiations and reduce the last row of the table to the same moments.
The programs and reproduction commands accompany the source.

\section{The five-dimensional certificate through exponent \texorpdfstring{\(3/4\)}{3/4}}\label{app:finite-five}

With \(g=\gamma\), \(p=1+g\), \(b=4-2g\) and \(r=1/s\), the numerator of the five-dimensional ratio is
\[
 T(s)=P R_{5,g}(s)=r^{-5}\sum_{2\le k<r} k^2(k^2-1)(r^2/k^2-1)^g,\qquad
 P=\tfrac12\Beta(5/2-g,1+g).
\]
The lattice now consists of integers, so the geometric kernel at the origin changes. Keep \(A(\theta)=2^g\zeta(-g,\theta)\) with its continuous periodic extension and \(Z(u)=\Gamma(u)\zeta(u)/(2\pi)^u\) as in Appendix~\ref{app:finite-four}.

\begin{proposition}\label{prop:explicit-five}
For \(0<g<1,\ 0<s\le1,\ \theta=\{1/s\}\) and \(D=\tfrac12\Beta(3/2-g,1+g)\), one has
\begin{equation}\label{eq:explicit-five}
 T(s)=P-Ds^2+s^pA(\theta)+hs^{b+1}+R,\qquad
 |R|\le Ls^{b+3}+U(s,g)s^{p+1},
\end{equation}
where
\begin{align*}
 h&=2\sin(\pi g)\big[Z(b+1)+Z(b-1)\big],\qquad
 L=2\big[Z(b+3)+Z(b+1)\big],\\
 U(s,g)&=2^{1+g}\left[
  (b+g/2)\sum_{j=0}^4\binom4j s^j Z(p+1+j)
  +s\sum_{j=0}^3\binom3j s^j Z(p+j)\right].
\end{align*}
The bound is uniform in \(\theta\), including zero. For every \(g_0>0\), its remainder coefficients \(L\) and \(U\) are bounded on \(g_0\le g<1,\ 0<s\le1\).
\end{proposition}

\begin{proof}
Put \(f(z)=(z^b-s^2z^{b-2})(1-z^2)^g\) on \((0,1)\), with the zero extension on the real axis. The integral is \(P-Ds^2\). Its integer-lattice sum \(s\sum_{k\in\mathbb Z}f(sk)\) equals \(T(s)\), since both the origin and the extra node \(k=1\) contribute zero. Apply the upper half-strip deformation of Proposition~\ref{prop:explicit-four} to the positive frequencies \(m\ge1\). There is no half-lattice factor \((-1)^m\). After adding the complex conjugates and taking the Abel limit, both geometric factors are bounded by \((e^{2\pi y/s}-1)^{-1}\). At the origin \(y^{b-2}/(e^{2\pi y/s}-1)\) is integrable since \(b>2\). The right endpoint has the integrable bound \(O(y^{g-1})\). Both bounds decay exponentially after multiplication by any fixed polynomial at infinity. These estimates justify the contour limits, summation and Abel limit at every phase.

The lower endpoint contributes exactly
\[
 2\sin(\pi g)\int_0^\infty
 \frac{(y^b+s^2y^{b-2})(1+y^2)^g}{e^{2\pi y/s}-1}\dd y,
\]
since \(-\sin(\pi b/2)=\sin(\pi g)\). Dropping \((1+y^2)^g\) gives \(hs^{b+1}\) by the moment identity
\(\int_0^\infty y^{u-1}(e^{2\pi y/s}-1)^{-1}\dd y=s^uZ(u)\) for \(u>1\). Its replacement error is at most \(Ls^{b+3}\) because \(0\le (1+y^2)^g-1\le y^2\).

Using \(H_c(y)=(1+iy)^c(1+iy/2)^g\) from Appendix~\ref{app:finite-four}, the upper endpoint gives
\[
 2\Re\int_0^\infty -i(-2iy)^g
 \frac{H_b(y)-s^2H_{b-2}(y)}{e^{2\pi y/s-2\pi i\theta}-1}\dd y.
\]
Replacing the numerator factor \(H_b-s^2H_{b-2}\) by one gives \(s^pA(\theta)\) by the same absolute Hurwitz Fourier series. Since \(2<b<4\), the product rule gives \(|H_b'(y)|\le(b+g/2)(1+y)^4\) and \(|H_{b-2}(y)|\le(1+y)^3\). Integration of the first bound yields \(|H_b(y)-1|\le(b+g/2)y(1+y)^4\). Expanding the two polynomial majorants and applying the moment identity gives \(U(s,g)s^{p+1}\). The moment arguments in \(L,U\) stay bounded away from one when \(g_0\le g<1\).
\end{proof}

\paragraph{Excluding all windows above a cutoff.}
A closed window \(N\) satisfies \(N+1\le r\le N+2\). Thus \(s\le S=(K+1)^{-1}\) in every \(N\ge K\). As in Appendix~\ref{app:finite-four}, an interior phase \(t\) gives the upper bound \(B=A(t)+|A'(t)|\) for \(\max A\) by concavity. The condition \(pB>2DS^{2-p}\) makes \(Bs^p-Ds^2\) increasing up to \(S\). All coefficients of the remaining upper bounds are positive. At each exponent where the condition holds,
\begin{equation}\label{eq:finite-five-tail}
 P\sup_{N\ge K} C_N(g)\le P-DS^2+BS^p+hS^{b+1}+LS^{b+3}+U(S,g)S^{p+1}.
\end{equation}

\paragraph{Enclosing the finite windows.}
With \(x=r^{-2}\), the objective on a closed window is
\[
 x^{5/2-g}\sum_{k=2}^{N+1}k^2(k^2-1)(k^{-2}-x)^g .
\]
The sum is positive and concave on the interior, and the power of \(x\) has strictly concave logarithm. Hence each window has a unique maximizing scale. At a common endpoint an increase of \(\delta\) in \(r\) adds a positive term of order \(\delta^g\), while the previous terms vary by \(O(\delta)\). Thus each globally winning scale is interior.

Write \(q_k=r^2/k^2-1\), and let brackets denote averages with weights \(k^2(k^2-1)q_k^g\). At an interior scale the two derivatives of \(\log T\) used in the finite comparison are
\[
 H=\partial_{\log r}\log T=\langle2g/q_k-(5-2g)\rangle,\qquad
 E=\partial_g\log T=\langle\log q_k\rangle.
\]
A trial log value bounds \(F_N=\log(P C_N)\) below. Its value plus \(r^2|H|/2\) times the width in \(x\) bounds \(F_N\) above by concavity. Signs of \(H\) at two scales can shorten the interval enclosing the maximizer. At a fixed scale, the second exponent derivative of \(\log T\) is the variance of \(\log q_k\), so \(F_N\) and the tail supremum are convex in \(g\). The chord and tangent tests of Appendix~\ref{app:finite-four} thus eliminate competitors on a whole closed exponent cell. Where two neighbors \(i,i+1\) remain, the derivative of their log difference is at least \(F'_{i+1}(l)-F'_i(u)\) for endpoints \(l,u\). The derivative \(F'_N\) equals \(E\) at the optimizer by the same compactness argument. A strictly positive lower bound for the difference and opposite endpoint signs certify a unique transverse tie.

\paragraph{Coverage.}
The 128-bit Arb calculation in the source archive starts each block with every \(1\le N<K\) and the tail \eqref{eq:finite-five-tail}. It checks the monotonicity condition for each tail bound. All final comparisons enclose their values and derivatives in balls. The 22 consecutive blocks from \(0.14497\) to \(3/4\) give 12,472 accepted cells and all 541 adjacent crossings in order. Shared endpoints have identical unique winners. On the last block \(K=680\), so the calculation tests 679 finite windows before elimination. Each recorded bracket has rational endpoints of denominator \(10^{12}\), width at most \(10^{-10}\), and a positive lower bound for the local slope difference.

A separate 160-bit calculation uses physical multiplicities \(k^2(k^2-1)/12\) and \(y=(N+1)^2/r^2\le1\). The log objective \(J\) satisfies \(J''\le-(5/2-g)\). At an interior trial \(w\), the true log maximum is between \(J(w)\) and \(J(w)+J'(w)^2/[2(5/2-g)]\). These enclosures confirm the signs at all 1,082 bracket endpoints. The source archive contains the block transcripts and instructions to replay the checks.

A further implementation at 176 bits encloses each objective independently. At a trial \(w\) in energy coordinates write the objective as \(x^{5/2-g}S_g(x)\). With \(k=-S_g'(w)>0\), concavity gives \(S_g(x)\le S_g(w)+k(w-x)\). The maximum of \(x^{5/2-g}[S_g(w)+k(w-x)]\) gives an upper bound, while the trial supplies a lower one. This checker encloses optimized slopes by strong concavity and compares the tail using the same quadrature inequality. All 22 primary transcripts also agree byte for byte with an independent replay.

\section{The complete five-dimensional staircase}\label{app:complete-five}

\begin{theorem}\label{thm:complete-five}
In dimension five there are strictly increasing exponents
\(\gamma_N\uparrow1,\ N=1,2,\ldots\). Window one uniquely maximizes
below \(\gamma_1\). Precisely windows \(N,N+1\) maximize at
\(\gamma_N\), with \((C_{N+1}-C_N)'(\gamma_N)>0\).
Window \(N+1\) uniquely maximizes on \((\gamma_N,\gamma_{N+1})\).
Each winning window has a unique interior optimizing scale.
\end{theorem}

By Theorem~\ref{thm:finite-five}, 542 is the unique winning window at
\(3/4\), and all preceding transitions are known. We extend the ordering
to \(3/4\le g=\gamma<1\). In dimension five the origin coefficient in
\eqref{eq:explicit-five} remains bounded as \(g\uparrow1\). Its order
in \(s\) permits us to include it in the derivative errors throughout
the range of candidate windows.

\paragraph{A uniform exclusion.}
Put \(\ee=1-g,\ v=s^\ee,\ S=1/316,\ b=4-2g\), and keep \(p,D,h,R\)
from Proposition~\ref{prop:explicit-five}. In the variable \(t=s^2\)
the normalized Riesz-order argument in Appendix~\ref{app:complete-four}
applies with \(5/2\) in place of 2. More explicitly, for
\(g+\delta<5/2,\ \delta>0\),
\[
 T_{g+\delta}(t)=
 \frac{\Gamma(1+g+\delta)t^{5/2-g-\delta}}{\Gamma(1+g)\Gamma(\delta)}
 \int_t^\infty (u-t)^{\delta-1}u^{g-5/2}T_g(u)\dd u .
\]
The same integral takes \(P_{5,g}\) to \(P_{5,g+\delta}\).
At \(3/4\) all windows \(N\le315\) satisfy \(C_N<0.99999995\) by the
energy-coordinate upper bound in Appendix~\ref{app:finite-five},
evaluated in \texttt{prefix.py}. Therefore this entire initial range of
scales stays below the semiclassical value.

Outside it \(s\le S\). The same script checks
\[
 D>0.422,\qquad \max(h,0)+LS^2+U(S,g)<0.75,\qquad
 0.103-D/4+0.75S<0.
\]
It uses \(h=\zeta(-b)-\zeta(2-b)\) from the functional equation,
which is regular at \(g=1\). Since \(b+1-p=1+3\ee\),
\eqref{eq:explicit-five} and \(\max A<0.103\) imply
\((T-P_{5,g})/s^p\le0.103-Dv+0.75s<0\) when \(v\ge1/4\).
All phase bounds on \(A=2^g\zeta(-g,\theta)\) from
Appendix~\ref{app:complete-four} apply unchanged.

\paragraph{Optimizing the phase in the surviving windows.}
The contour integrals of Proposition~\ref{prop:explicit-five} define the
excess \(E\) at independent \(s,\theta\), with
\(E=s^p(A-Dv)+h s^{b+1}+R\). For \(r=n+1+\theta,\ s=1/r\) and a
real label \(n\) let \(M(n,g)=\max_{0\le\theta\le1} E\).
At integers \(M(N,g)=P_{5,g}(C_N-1)\). Define
\(n_0=\max\{315,4^{1/\ee}-2\}\).
The two exclusions give negative excess at every integer below \(n_0\)
and at the possibly noninteger endpoint \(n_0\). Indeed for \(n_0>315\)
all phases there have \(v\ge1/4\). Above \(n_0\), \(s\le S\) and
\(v<0.251\), since \(((n+2)/(n+1))^\ee\le(317/316)^{1/4}\).
For each fixed \(\ee>0\), \(M>0\) for large \(n\) by testing
\(\theta=0.45\), whereas uniformly in phase \(E\to0\).

Write \(D_s=s\partial_s\) and define \(e_j=s^{-p}D_s^j(hs^{b+1}+R)\)
at fixed independent \(s,\theta\). The estimates at the end of this
appendix give
\[
 |e_0|<0.20s,\quad |e_1|<0.52s,\quad |e_2|<1.52s,\quad
 |e_{1,g}|<0.05 .
\]
On \(I=[1/4,3/4]\) we also have
\[
 |e_{0,\theta}|<0.8s,\quad |e_{1,\theta}|<2.3s,\quad
 |e_{0,\theta\theta}|<10s,\quad |e_{0,\theta g}|<18s.
\]
Set
\[
 J=s^{-p}D_s E=pA-2Dv+e_1,\qquad
 L_1=D_sJ=-2\ee Dv+e_2-pe_1,\qquad K=(p+1)J+L_1 .
\]
The respective absolute values are below \(0.80,0.093,2.50\), using
\(|A|<0.23\) and \(D<0.67\). For a maximizing phase \(\theta\),
compare to \(0.45\) at the same label. Moving to the common radius for
\(0.45\) costs at most \((317/316)^2\,0.80S\) in units of its \(s^p\)
by integrating \(D_s E\) across the change in \(\log s\). The two
errors at common radius cost at most \(2(0.20)S\). We obtain
\(A(\theta)>A(0.45)-0.004>0.075\). By concavity and the phase value
gap \(A(0.45)-\max(A(1/4),A(3/4))>0.023\), all maximizers are in
the interior of \(I\).

The full second phase derivative at fixed \(n\), divided by \(s^p\),
is \(Q=A_{\theta\theta}+e_{0,\theta\theta}-2sJ_\theta+s^2K\),
with \(J_\theta=pA_\theta+e_{1,\theta}\) evaluated at fixed \(s\).
On \(I\), \(A_{\theta\theta}<-1.26,\ |A_\theta|<2\), hence \(Q<-1\).
The unique maximizing phase is smooth and satisfies
\(A_\theta+e_{0,\theta}=sJ\). Thus \(|A_\theta|<1.60S<0.006\).
The phase derivative comparisons at \(0.35,0.56\) from
Appendix~\ref{app:complete-four} confine it to \((0.35,0.56)\),
where \(-0.24<A_g<0.13,\ |A_{\theta g}|<1.5\).

\paragraph{Derivative signs and completion.}
At the maximizing phase let \(V=sK-J_\theta,\ \ell=\log(1/s)\).
Since \(\partial_n s=-s^2\) and \(\partial_\theta s=-s^2\) at fixed
\(n\), the formulas of Appendix~\ref{app:complete-four} give
\begin{align*}
 M_n&=-s^{p+1}J,\qquad M_{nn}=s^{p+2}(K-V^2/Q),\qquad
 \theta_n=-sV/Q,\\
 s^{-p-1}M_{ng}&=\ell J-J_g-(V/Q)(A_{\theta g}+e_{0,\theta g}-sJ_g).
\end{align*}
In \(|J|\le0.01\ee\), the bounds \(pA>1.75(0.075),\
pA\le p\max A<0.179\) imply
\[
 0.127<2Dv<0.184,\qquad 0.094<v<0.219,\qquad s/\ee<0.0093.
\]
For the last inequality use monotonicity of \(0.219^{1/\ee}/\ee\)
through \(\ee=1/4\). Consequently
\(-0.209<L_1/\ee<-0.103,\ K<-0.073\ee,\ |K|<0.24\ee\).
Stationarity gives \(|J_\theta|<3.91s,\ |V|<3.97s\).
As \(s^2\le S(0.0093)\ee\), the formula for \(M_{nn}\) gives
\(M_{nn}<0\). Along the optimizer,
\[
 |dJ/dn|\le s|L_1|+(|J_\theta|+s|L_1|)s|V/Q|<0.001\ee.
\]

At fixed \(s,\theta\),
\(\ell J-J_g=\ell(J+2Dv)-A-pA_g+2D_gv-e_{1,g}\). This exceeds
\(0.40\) because \(J+2Dv>0.1245,\ \ell\ge\log316,\ A+pA_g<0.363,\
D_g>0.55\). Also
\[
 s|J_g|<
 S\big[0.103+2(0.24)+2(1.7)(0.219)+0.05+0.184\log316\big]<0.008 .
\]
Here \(D_g<1.7\) and \(s\ell\le S\log316\).
The phase correction to the mixed derivative is bounded by
\(3.97S(1.5+18S+0.008)<0.02\), so \(M_{ng}>0\).

Now \(M\) has a positive interior maximum \(m\), and every critical
point has \(J=0\) and \(M_{nn}<0\). There can only be one, since two
local maxima would have an interior minimum between them. At \(m\) the
radius bound gives \(m+2>(0.219)^{-1/\ee}>434\); it also exceeds
\(4^{1/\ee}\) by a factor at least \((0.25/0.219)^4\). Thus \(m-1>n_0\).
The bound on \(|dJ/dn|\) prevents escape from \(|J|\le0.01\ee\) within
one unit of \(m\). Hence \(M_{nn}<0<M_{ng}\) on \([m-1,m+1]\).
The difference \(M(x+1,g)-M(x,g)\) decreases strictly in \(x\) and
increases strictly in \(g\) for \(m-1\le x\le m\). Its opposite signs
at the endpoints give a unique zero \(\nu(g)\in(m-1,m)\), with
\(\nu'>0\). The strict unimodality of \(M\) gives the sole winning
integer \(\lceil\nu\rceil\) when \(\nu\) is noninteger and precisely
\(N,N+1\) at \(\nu=N\). At a tie the positive \(g\)-derivative of the
difference gives \((C_{N+1}-C_N)'>0\), as \(P_{5,g}>0\).
The bound on \(m+2\) gives \(\nu\to\infty\), and
Theorem~\ref{thm:finite-five} forces \(541<\nu(3/4)<542\).
The uniqueness and interiority of each winning physical scale were
proved in Appendix~\ref{app:finite-five}. This completes the proof of
Theorem~\ref{thm:complete-five}.

\paragraph{Coefficient and remainder estimates.}
Program \texttt{moments5.py} uses 96-bit Arb arithmetic on 256 rational
intervals covering \(0\le\ee\le1/4\) to verify
\[
 .422<D<.67,\qquad .55<D_g<1.7,\qquad |h|<.55,\qquad |h_g|<2.6 .
\]
Here \(D_g=D[\psi(1+g)-\psi(3/2-g)]\) and
\(h_g=2[\zeta'(-b)-\zeta'(2-b)]\). The latter is evaluated by the
two-correction Euler--Maclaurin enclosure with differentiated remainder
from Appendix~\ref{app:complete-four}, at arguments above \(-3\).
For \(\rho_j=s^{-p}D_s^jR\) it verifies the all-phase bounds
\[
 |\rho_0|<.18s,\quad |\rho_1|<.48s,\quad |\rho_2|<1.4s,\quad
 |\rho_{1,g}|<15s .
\]
The bounds for \(e_{0,\theta},e_{1,\theta},e_{0,\theta\theta},
e_{0,\theta g}\) on \(I\) are verified directly for \(\rho\),
since the origin residue has no phase dependence.

To derive the inequalities evaluated by the program, rescale \(y=su\)
in the two contours of Proposition~\ref{prop:explicit-five}. The
polynomial majorants of Appendix~\ref{app:complete-four} now use
\((1+y)^4,(1+y)^3\) for \(H_b,H_{b-2}\) and for their first two
ordinary derivatives with the same coefficient polynomials
\(c_1(\alpha),c_2(\alpha)\). These powers follow by differentiating the
two factors of \(H_\alpha\), with \(2<b\le5/2\).
The coefficient on \(s^2H_{b-2}\) is one. On the lower contour the
weight is \(u^b+u^{b-2}\) and the kernel is
\((e^{2\pi u}-1)^{-1}\), so each moment of \(u^{z-1}\) is \(Z(z)\).
The \(y^2\) gain from \((1+y^2)^g-1\), followed by division by \(s\),
leaves a factor \(s^{2+3\ee}\le S^2\), or
\(s^{2+3\ee}|\log s|\le S^2\log(1/S)\) after differentiation in \(g\).
All lower moments are then integrable, including the factors
\(u+u^{-1/2}\) majorizing \(|\log u|\). The upper contour has the same
phase kernel and \(g\)-derivative bounds as in Appendix~\ref{app:complete-four}.
Thus the table follows by expanding nonnegative polynomial majorants
and enclosing the resulting gamma and Bose moments.

Finally \(e_j=\rho_j+(b+1)^j h\,s v^3\) and \(v<0.251\). For
\(e_{1,g}\) the extra term has magnitude at most
\[
 [3.5(2.6)+2(0.55)]S(0.251)^3+
 3(3.5)(0.55)(0.251)^3 S\log316 .
\]
Adding \(15S\) gives the asserted bound \(0.05\).


\begin{thebibliography}{9}
\bibitem{CCWZ}
T.~Carvalho Corso, T.~Weidl and Z.~Zeng.
Lieb--Thirring inequalities for the shifted Coulomb Hamiltonian.
\emph{J. Spectr. Theory} 15 (2025), no.~3, 1139--1165.
\doi{10.4171/JST/574}. \href{https://arxiv.org/abs/2409.01291v3}{arXiv:2409.01291v3}.
\bibitem{FHN}
R.~L. Frank, B.~Helffer and F.~Nicoleau.
Optimal Riesz mean inequalities for the Coulomb Hamiltonian.
Preprint, 2026. \href{https://arxiv.org/abs/2610.34181v1}{arXiv:2610.34181v1}.
\doi{10.48550/arXiv.2610.34181}.
\bibitem{Pei}
Y.~R. Pei.
Sharp constants for Riesz means of the three-dimensional Coulomb Hamiltonian below the critical exponent.
Zenodo, version 2, 2026. \doi{10.5281/zenodo.25018393}.
\bibitem{PeiStair}
Y.~R. Pei.
Sharp constants for Riesz means of the three-dimensional Coulomb Hamiltonian below the critical exponent.
Zenodo, version 3, 2026. \doi{10.5281/zenodo.25025632}.
\bibitem{PeiFull}
Y.~R. Pei.
Sharp constants for Riesz means of the three-dimensional Coulomb Hamiltonian below the critical exponent.
Zenodo, version 4, 2026. \doi{10.5281/zenodo.25026027}.
\bibitem{DLMF}
NIST Digital Library of Mathematical Functions.
\href{https://dlmf.nist.gov/25.11.E9}{Hurwitz zeta function, Eq.~25.11.9}.
\end{thebibliography}
\end{document}